\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\coker}{\operatorname{coker}}
\newcommand{\htb}{\operatorname{ht}}
\newcommand{\nn}[1]{\langle\!\langle #1\rangle\!\rangle}

\begin{document}

\title[Integral relation bases on labelled stars]{Integral relation bases and finite tests on labelled stars}
\author{Fereydoun Memarzanjany}

\subjclass[2020]{Primary 20F05, 20C07; Secondary 20J05, 20E26, 57M07}
\keywords{Word-labelled stars, Wirtinger presentations, relation modules, Fox free differential calculus, superperfect kernels, residual finiteness, profinite completion}
\date{2 January 2027}

\begin{abstract}
Let $F$ be free on $x_0,\ldots,x_k$ with $k\ge1$, let $\pi\colon F\twoheadrightarrow G$ have kernel $E$, and write $P=E/[E,E]$. Compatible word labels give $k$ conjugacy relators in $E$ and a star group mapping onto $G$. For a specified free-by-cyclic group we construct a nine-vertex star whose relators freely generate $P$ over $\mathbb{Z}G$ while the kernel maps onto $A_5$. We give a module construction and an exact certificate. More generally, fix compatible labels whose relators generate $P$ and a derivative order $m\ge1$. For any finite list of finite groups and any nonempty finite set of sufficiently large primes chosen afterward, one can preserve projected labels, integral rows and evaluated Fox derivatives through order $m$, force factorization through $G$ for maps to the listed groups, and map the adjusted kernel onto the product of the corresponding $\mathrm{PSL}_2(\mathbb{F}_p)$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In a Wirtinger presentation, relations identify pairs of generators up to conjugation. The case of deficiency one with infinite cyclic abelianization is related to ribbon groups by Friedl and Teichner~\cite[Theorem~2.1, p.~2135]{FriedlTeichner2005}. In a \emph{word-labelled star} we fix a root and identify every other generator with a conjugate of that root by a word in the vertex generators. A label of several letters can be subdivided into single-letter conjugations by introducing intermediate vertices. Given a surjective homomorphism $\pi\colon F\twoheadrightarrow G$ from the free group on the vertices to a target group $G$ that kills the $k$ star relators, the fundamental question is whether the induced surjection $q\colon S\twoheadrightarrow G$ from the presented star group $S$ is an isomorphism, or whether linear and finite-quotient invariants over $G$ can certify triviality of $K=\ker q$.

Linearization over the integral group ring $A=\Z G$ passes through the relation module $P=E/[E,E]$ of $E=\ker\pi$, the first integral homology of the regular $G$-cover of the $(k+1)$-petal rose (Lemma~\ref{lem:lyndon-seq}). If the classes of the $k$ star relators form a free left $A$-basis of $P$, then the $G$-cover of the presentation two-complex of $S$ is acyclic, $H_1(K;\Z)=H_2(K;\Z)=0$, and every homomorphism from $S$ into a solvable group factors uniquely through $G$. One might still hope that combining a full integral relation basis over the noncommutative ring $\Z G$ with higher-order evaluated Fox derivatives~\cite[\S\S1--4]{Fox1953} or finite-quotient tests could force $K=1$.

We show that these data can coexist with a nontrivial kernel. The classical relation lifting problem asks whether \emph{some} representatives of given module generators normally generate $E$ (see Linton~\cite[Problem~1.5 and Corollary~1.7]{Linton2024} for the question and a cyclic case). Our concern is the kernel for particular representatives constrained to have star form. Other representatives of the same classes may behave differently.

We first construct an explicit nine-vertex word-labelled star over a two-generator free-by-cyclic group $G\cong F_5\rtimes\Z$ whose eight relators freely generate $P$ over $\Z G$, while its superperfect kernel $K$ admits a surjective homomorphism onto the alternating group $A_5$. We establish this both by a short conceptual right-module completion in $A/(q_0-1)A$ using eight column shears and by a separate integer certificate for specific words. We then prove as part of a unified algebraic framework that whenever $k\ge1$ compatible star relators generate $P$ and a finite derivative order $m\ge1$ is fixed in advance, there exist multipliers in a derived term $E^{(s)}$ with $2^s>m$. Every element of $E^{(s)}$ preserves the evaluated iterated Fox derivatives of the labels and relators through order $m$ and preserves the given generating classes in $P$. When the initial rows form a free basis, those same classes remain a free basis. The multipliers used for the finite tests and the projective product are the ones constructed in the proof of Theorem~\ref{thm:fox-adjust}. They depend on the finite list and on the primes chosen afterward. They enforce exact homomorphism agreement with $G$ on that list, and they map $K$ onto $\prod_{p\in\mathcal{P}}\PSL_2(\F_p)$ for any nonempty finite set $\mathcal{P}$ of sufficiently large primes. For an arbitrary element of $E^{(s)}$, the guaranteed conclusions are the derivative filtration and the unchanged classes.

\begin{definition}\label{def:star}
Let $k\ge 1$ be an integer, let $F=F(x_0,x_1,\dots,x_k)$ be the free group on $k+1$ generators with root $x_0$ and leaves $x_1,\dots,x_k$, and let $\pi\colon F\twoheadrightarrow G$ be a surjective group homomorphism (a \emph{surjective marking}) with kernel $E=\ker\pi$ and root mark $\mu=\pi(x_0)\in G$. Write $A=\Z G$ for the integral group ring, $\varepsilon\colon A\to\Z$ for the augmentation map $\sum n_g g\mapsto\sum n_g$, $I_G=\ker\varepsilon$ for the augmentation ideal, and $\bar{\pi}\colon\Z F\twoheadrightarrow A$ for the induced ring surjection with two-sided kernel ideal $I=\ker\bar{\pi}$.
\begin{enumerate}
\item The \emph{relation module} $P=E/[E,E]$ is a left $A$-module under conjugation: for $g=\pi(w)\in G$ ($w\in F$) and $e\in E$, $g\cdot[e]=[wew^{-1}]$.
\item A tuple of words $(u_1,\dots,u_k)\in F^k$ is a tuple of \emph{compatible word labels} for $\pi$ if its associated \emph{star relators} satisfy
\begin{equation}\label{eq:star-rel}
r_i = x_0 u_i x_i^{-1} u_i^{-1} \in E \qquad (1\le i\le k),
\end{equation}
equivalently $\pi(x_i)=\pi(u_i)^{-1}\mu\pi(u_i)$ in $G$. Several vertices may share the same mark in $G$. The associated \emph{word-labelled star group} is $S=F/\nn{r_1,\dots,r_k}_F$, equipped with the induced surjection $q\colon S\twoheadrightarrow G$ and kernel $K=\ker q=E/\nn{r_1,\dots,r_k}_F$, whose abelianization is $K^{\mathrm{ab}}\cong P/\sum_{i=1}^k A[r_i]$.
\item Left-multiplying $u_i$ by $h_i\in E$ produces a compatible label $u_i'=h_i u_i$ with $\pi(u_i')=\pi(u_i)$ and relator $r_i'=(x_0 h_i x_0^{-1})r_i h_i^{-1}\in E$, shifting the relation-module class by
\begin{equation}\label{eq:label-shift}
[r_i'] = [r_i] + (\mu - 1)[h_i] \quad\text{in } P.
\end{equation}
In particular, every choice with $h_i\in[E,E]$ leaves $[r_1],\dots,[r_k]\in P$ unchanged.
\item Following Fox~\cite[pp.~549--550, (1.2), (1.6) and (2.1)]{Fox1953}, the \emph{left Fox derivatives} $\partial_j=\partial/\partial x_j\colon\Z F\to\Z F$ ($0\le j\le k$) are the unique $\Z$-linear maps satisfying $\partial_j(x_\ell)=\delta_{j\ell}$ and
\begin{equation}\label{eq:fox-left}
\partial_j(\alpha\beta) = \partial_j(\alpha)\,\varepsilon_F(\beta) + \alpha\,\partial_j(\beta) \qquad (\alpha,\beta\in\Z F),
\end{equation}
where $\varepsilon_F\colon\Z F\to\Z$ is augmentation on $\Z F$, so $\partial_j(1)=0$ and $\partial_j(x_\ell^{-1})=-\delta_{j\ell}x_\ell^{-1}$. For $t\ge 1$ and $\mathbf{j}=(j_1,\dots,j_t)\in\{0,\dots,k\}^t$, the iterated derivative of order $t$ is $\partial_{\mathbf{j}}=\partial_{j_1}\circ\dots\circ\partial_{j_t}$, with $\partial_{\emptyset}=\mathrm{id}_{\Z F}$ at order $t=0$, and its \emph{evaluated} value in $A=\Z G$ is $\bar{\pi}(\partial_{\mathbf{j}}(\alpha))$.
\end{enumerate}
\end{definition}

Write $E^{(0)}=E$ and $E^{(s+1)}=[E^{(s)},E^{(s)}]$ for the derived series of $E$. Our first main theorem combines finite-target agreement and simultaneous simple-group kernel detection with preservation of the integral row classes and all evaluated Fox derivatives through any prescribed finite order.

\begin{theorem}\label{thm:fox-adjust}
Let $k\ge 1$, let $\pi\colon F\twoheadrightarrow G$ be a surjective marking on $F=F(x_0,\dots,x_k)$, and fix compatible initial word labels $u_1,\dots,u_k\in F$ whose relator classes $[r_1],\dots,[r_k]$ generate $P=E/[E,E]$ as a left $A$-module. Fix an integer $m\ge 1$ and choose $s\ge 1$ with $2^s>m$. Then for every finite list $\mathcal{T}$ of finite groups, there exists an explicit integer bound $b\ge 4$ (depending only on $u_1$ and $\mathcal{T}$) such that for every nonempty finite set $\mathcal{P}$ of distinct primes $p>b$, there exist multipliers $h_1,\dots,h_k\in E^{(s)}$ for which the adjusted labels $u_i'=h_i u_i$ ($1\le i\le k$), relators $r_i'=x_0 u_i' x_i^{-1}(u_i')^{-1}$, star group $S'=F/\nn{r_1',\dots,r_k'}_F$, induced surjection $q'\colon S'\twoheadrightarrow G$, and kernel $K'=\ker q'$ satisfy:
\begin{enumerate}
\item\label{itm:adj-fox} $\pi(u_i')=\pi(u_i)$ in $G$, $[r_i']=[r_i]$ in $P$, and $\bar{\pi}(\partial_{\mathbf{j}}(u_i'))=\bar{\pi}(\partial_{\mathbf{j}}(u_i))$ and $\bar{\pi}(\partial_{\mathbf{j}}(r_i'))=\bar{\pi}(\partial_{\mathbf{j}}(r_i))$ in $\Z G$ for every $1\le i\le k$ and every multi-index $\mathbf{j}$ of order $0\le|\mathbf{j}|\le m$;
\item\label{itm:adj-solv} $K'$ is perfect, and precomposition with $q'$ induces a bijection $\Hom(G,H)\xrightarrow{\sim}\Hom(S',H)$ for every solvable group $H$ and for every finite group $H\in\mathcal{T}$;
\item\label{itm:adj-psl2} there is a surjective homomorphism
\begin{equation}\label{eq:psl2-prod}
\bar{\rho}\colon S' \twoheadrightarrow \prod_{p\in\mathcal{P}}\PSL_2(\F_p)
\end{equation}
whose restriction $\bar{\rho}|_{K'}\colon K'\twoheadrightarrow\prod_{p\in\mathcal{P}}\PSL_2(\F_p)$ is surjective.
\end{enumerate}
Specifically, letting $\rho_0\colon F\to\SL_2(\Z)$ send $x_1\mapsto\bigl(\begin{smallmatrix}1&0\\-2&1\end{smallmatrix}\bigr)$ and every $x_j$ ($j\ne 1$) to $\bigl(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\bigr)$, the upper-right entry $c$ of $\rho_0(r_1)$ satisfies $c\equiv 2\pmod 4$ (in particular $c\ne 0$), and the three conclusions hold whenever every $p\in\mathcal{P}$ satisfies
\begin{equation}\label{eq:prime-bound}
p\ge 5, \qquad p\nmid c, \qquad \frac{p(p^2-1)}{2} > \max\bigl(\{1\}\cup\{|T| : T\in\mathcal{T}\}\bigr).
\end{equation}
\end{theorem}

\begin{remark}\label{rem:quantifiers}
Table~\ref{tab:quantifiers} summarizes the quantifier dependencies in Theorem~\ref{thm:fox-adjust}. Three boundaries are sharp:
\begin{enumerate}
\item \emph{Finite versus infinite derivative order:} If two words $w',w\in F$ satisfy $\bar{\pi}(\partial_{\mathbf{j}}(w'))=\bar{\pi}(\partial_{\mathbf{j}}(w))$ for \emph{every} finite order $|\mathbf{j}|\ge 0$, applying $\varepsilon\colon\Z G\to\Z$ yields $\varepsilon_F(\partial_{\mathbf{j}}(w'-w))=0$ for all $\mathbf{j}$, so $w'-w\in\bigcap_{n\ge 1}(\ker\varepsilon_F)^n=\{0\}$ and $w'=w$ in $F$ by Fox's uniqueness theorem~\cite[p.~556, (4.1), (4.3) and (4.4)]{Fox1953}. Likewise, a single fixed discrete star possessing a nontrivial finite detector $Q_0$ cannot match $G$ on $\mathcal{T}=\{Q_0\}$ when $G$ is finitely generated.
\item \emph{Necessity of $k\ge 1$:} At $k=0$, $F=\langle x_0\rangle$ is infinite cyclic; generation of $P=E/[E,E]$ by zero rows forces $E=[E,E]\le[F,F]=\{1\}$, so $K=\{1\}$ and no nontrivial detector can exist.
\item \emph{Necessity of initial $P$-generation:} Dropping the hypothesis that $[r_1],\dots,[r_k]$ generate $P$ allows a finite solvable quotient detecting the kernel that no adjustment in $[E,E]$ can remove (Proposition~\ref{prop:neg-controls}\eqref{itm:neg-nongen}).
\end{enumerate}
\end{remark}

\begin{table}[htbp]
\centering
\caption{Quantifier order and parameter dependencies in Theorem~\ref{thm:fox-adjust}.}\label{tab:quantifiers}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Stage & Depends on \\
\midrule
Leaf count $k\ge 1$, marking $\pi$, initial $u_i$ & Initial setup & Fixed once \\
Integral row classes $[r_i]\in P$ & Initial setup & Fixed once (generating $P$) \\
Evaluated Fox derivatives ($0\le|\mathbf{j}|\le m$) & Before $\mathcal{T}$ & Fixed by $u_i$ and $m\ge 1$ \\
Derived depth $s\ge 1$ ($2^s>m$) & Before $\mathcal{T}$ & Requested order $m$ alone \\
Exceptional integer $c\equiv 2\pmod 4$ & Before $\mathcal{T}$ & Initial first label $u_1$ alone \\
Prime bound $b$ and prime set $\mathcal{P}$ & After $\mathcal{T}$ & $u_1$ and the size bound in~\eqref{eq:prime-bound} \\
Adjusted discrete labels $u_i'=h_i u_i$ & Final step & $u_i$, $s$, $\mathcal{T}$, and $\mathcal{P}$ \\
\bottomrule
\end{tabular}
\end{table}

When $G$ has a finite presentation of deficiency one, finite-target agreement requires no initial integral-basis certificate if one permits adjustments in $E$ rather than $[E,E]$. Compactness of $\widehat{F}$ then yields a single profinite solution, while an erasure and Tietze-expansion argument provides a fixed finite star size and fixed $P$-generating row classes chosen before any finite test list.

\begin{theorem}\label{thm:deficiency-one}
Suppose $G$ admits a finite presentation with $d\ge 1$ generators and $d-1$ relations. Let $k\ge 1$, let $\pi\colon F\twoheadrightarrow G$ be any surjective marking on $F=F(x_0,\dots,x_k)$, and let $u_1,\dots,u_k\in F$ be any compatible initial word labels.
\begin{enumerate}
\item\label{itm:def1-finite} For every finite list $\mathcal{T}$ of finite groups, there exist $g_1,\dots,g_k\in E$ such that the intermediate labels $\tilde{u}_i=g_i u_i$ have star relators $\tilde{r}_i$ whose images in the joint image $L$ of $F$ under all maps to the listed groups normally generate the image of $E$ in $L$. Applying the simple-detector step of Theorem~\ref{thm:fox-adjust} to $(\tilde{u}_1,\dots,\tilde{u}_k)$ (with prime bound~\eqref{eq:prime-bound} computed from the integer $\tilde{c}\equiv 2\pmod 4$ of $\tilde{r}_1$), for every nonempty finite set $\mathcal{P}$ of distinct primes satisfying~\eqref{eq:prime-bound} there exist $h_1,\dots,h_k\in E$ such that $u_i'=h_i u_i$ preserves $\pi(u_i')=\pi(u_i)$, induces bijections $\Hom(G,T)\xrightarrow{\sim}\Hom(S',T)$ for all $T\in\mathcal{T}$, and admits $\bar{\rho}\colon S'\twoheadrightarrow\prod_{p\in\mathcal{P}}\PSL_2(\F_p)$ with $\bar{\rho}(K')=\prod_{p\in\mathcal{P}}\PSL_2(\F_p)$. The same conclusion holds for any fixed word-labelled tree on $x_0,\dots,x_k$ with compatible projected edge labels.
\item\label{itm:def1-profinite} In the profinite completion $\widehat{F}$, let $\overline{E}$ denote the closure of $E$. There exists a single tuple $(\hat{h}_1,\dots,\hat{h}_k)\in\overline{E}^k$ such that the profinite labels $\hat{u}_i=\hat{h}_i u_i\in\widehat{F}$ have the prescribed images in $\widehat{G}$ and the closed normal subgroup of $\widehat{F}$ generated by $\hat{r}_i=x_0\hat{u}_i x_i^{-1}\hat{u}_i^{-1}$ ($1\le i\le k$) equals $\overline{E}$, presenting $\widehat{F}/\overline{E}\cong\widehat{G}$ in the profinite category (without the discrete $\PSL_2(\F_p)$ detectors). If the initial discrete rows $[r_1],\dots,[r_k]$ already generate $P$, then $(\hat{h}_1,\dots,\hat{h}_k)$ may be chosen in the closure $\overline{[E,E]}^k$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:uniform-vertices}
Let $G$ admit a finite presentation with $d\ge 1$ generators and $d-1$ relations, and let $\mu\in G$ be an element whose normal closure in $G$ is all of $G$. Then there exist a single integer $k\ge 1$, a surjective marking $\pi\colon F(x_0,\dots,x_k)\twoheadrightarrow G$ sending $x_0\mapsto\mu$ and each $x_i$ to a conjugate of $\mu$, and fixed compatible initial labels $u_1,\dots,u_k\in F$ whose row classes $[r_1],\dots,[r_k]$ generate $P$, all chosen solely from the given presentation of $G$ and $\mu$ before specifying any derivative order $m\ge 1$, finite test list $\mathcal{T}$, or prime set $\mathcal{P}$, such that Theorem~\ref{thm:fox-adjust} applies directly to $(F,\pi,u_1,\dots,u_k)$.
\end{corollary}

Our second main result constructs an explicit nine-vertex integral relation basis with nontrivial superperfect kernel over a concrete two-generator free-by-cyclic group. Throughout Section~\ref{sec:nine-vertex}, uppercase letters in monospace words denote inverses of the corresponding lowercase generators ($\mathtt{A}=a^{-1}$, $\mathtt{B}=b^{-1}$, and similarly on vertex alphabets), and we fix the marked group
\begin{equation}\label{eq:marked-group}
G = \langle a,b \mid R = \mathtt{BBBAAbaBABa}\rangle, \qquad q_0 = \mathtt{AAbaBBABBa} \in G.
\end{equation}

\begin{theorem}\label{thm:nine-star}
Let $G$ and $q_0$ be given by~\eqref{eq:marked-group}. On the nine-vertex free group $F=F(\mathtt{q},\mathtt{p},\mathtt{s},\mathtt{r},\mathtt{w},\mathtt{f},\mathtt{g},\mathtt{h},\mathtt{i})$ with root $x_0=\mathtt{q}$, consider the surjective marking $\pi\colon F\twoheadrightarrow G$ defined by $\pi(\mathtt{q})=\pi(\mathtt{f})=\pi(\mathtt{g})=\pi(\mathtt{h})=\pi(\mathtt{i})=q_0$ and, with $c_0=ba$, $c_1=q_0 a$, $\rho_0=c_0 q_0 c_0^{-1}$, and $\rho_1=c_1 q_0 c_1^{-1}$ in $G$,
\begin{equation}\label{eq:nine-marks}
\pi(\mathtt{r})=\rho_0,\qquad \pi(\mathtt{w})=\rho_1,\qquad \pi(\mathtt{p})=c_0(\rho_0 q_0)^2,\qquad \pi(\mathtt{s})=c_1(\rho_1 q_0)^2.
\end{equation}
\begin{enumerate}
\item\label{itm:nine-conceptual} Starting from the compatible initial labels $(U_0,U_1,c_0^{-1},c_1^{-1},1,1,1,1)$ lifted to $F$ in Section~\ref{sec:nine-vertex}, eight column shears (each adding a right combination of other columns to one target) in the right $A$-module $A/(q_0-1)A$ lift to an invertible decomposition $TW^{-1}=M+(q_0-1)L$ in $\GL_8(A)$. Prepending lifts of the rows of $L$ in $E$ yields compatible word labels whose eight star relators form a free left $A$-basis of $P=E/[E,E]$, so the regular $G$-cover of the presentation two-complex is acyclic and $K=\ker(S\twoheadrightarrow G)$ satisfies $H_1(K;\Z)=H_2(K;\Z)=0$.
\item\label{itm:nine-a5} Write $N=E\cap F(\mathtt{q},\mathtt{f})$. For the certificate choices in (1), prepending eight explicit elements of $[N,N]\subseteq[E,E]$ yields the certified nine-vertex word-labelled star of Table~\ref{tab:nine-cert} (total reduced label length $3{,}158{,}641$ and total integral row support $128{,}308$), which retains the same free $A$-basis of $P$ and admits a surjective homomorphism $\sigma\colon S\twoheadrightarrow A_5$ (sending $\mathtt{f}\mapsto(2\,3\,4)$ and every other vertex to $(0\,1\,2)$) whose restriction $\sigma|_K\colon K\twoheadrightarrow A_5$ is surjective and sends the kernel element $\mathtt{qF}=\mathtt{q}\mathtt{f}^{-1}$ to $(0\,1\,2\,4\,3)$.
\item\label{itm:nine-apply} Theorem~\ref{thm:fox-adjust} applies to this nine-vertex star with all nine vertex marks~\eqref{eq:nine-marks}, all eight projected labels in $G$, and the entire free $A$-basis of $P$ held fixed.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:infinite-family}
There exists an infinite sequence $\{S_n\}_{n\ge 1}$ of nine-vertex word-labelled star groups over the fixed marking~\eqref{eq:nine-marks} of $(G,q_0)$ such that:
\begin{enumerate}
\item every $S_n$ has the same eight projected labels in $G$, the same free left $A$-basis of $P$, an acyclic $G$-cover, and a nontrivial superperfect kernel $K_n$;
\item for each $n\ge 1$, the labels and relators of $S_n$ agree with those of Theorem~\ref{thm:nine-star}\eqref{itm:nine-a5} in every evaluated iterated left Fox derivative in $\Z G$ through order $n$, and every homomorphism from $S_n$ into any solvable group or any finite group of order at most $n$ factors uniquely through $G$;
\item for all $1\le m<n$, $S_m$ and $S_n$ have nonisomorphic profinite completions $\widehat{S}_m\not\cong\widehat{S}_n$, and in particular $S_m\not\cong S_n$ as abstract groups.
\end{enumerate}
\end{corollary}

\begin{remark}[Scope boundaries and related work]\label{rem:scope}
Several boundaries are essential in interpreting Theorems~\ref{thm:fox-adjust}--\ref{thm:nine-star}.
\begin{enumerate}
\item \emph{No vertex minimality, four-mark basis, disk exterior, or Andrews--Curtis claim:} Subdividing multi-letter word labels into single-letter edges expands the vertex set. Nine vertices is not claimed to be minimal for an inexact integral basis over $(G,q_0)$. Although four conjugate marks generate $G$ (Lemma~\ref{lem:four-marks}) and therefore admit finite-list and profinite adjustments under Theorem~\ref{thm:deficiency-one}, no integral relation basis on four vertices is established here. Moreover, a word-labelled star over $(G,q_0)$ specifies no ribbon or slice disk exterior in $B^4$, no peripheral boundary identification for any knot, and no positive or negative conclusion for the ordinary or stable Andrews--Curtis conjectures~\cite[pp.~192--195]{AndrewsCurtis1965} or the slice--ribbon problem.
\item \emph{Adjacent work.} Related project manuscripts study Fox Jacobians for balanced trivial-group presentations and bimodule syzygies of Akbulut--Kirby differences. Here we work with a left relation module over a nontrivial group. A separate transfer-depth construction assumes an exact starting tree, uses the opposite convention for conjugators and enlarges the vertex set. In its fibre alphabet the mark written $\mathtt{AB}$ denotes $z_0^{-1}z_1^{-1}b$ in the notation of Lemma~\ref{lem:G-res-fin}. This element is conjugate to $q_0$. The literal word $a^{-1}b^{-1}$ in~\eqref{eq:marked-group} has height three. No exact starting tree at $q_0$ is assumed or supplied here.
\item \emph{Fixed word.} Proposition~\ref{prop:fixed-detector} separately uses the repeated mark at $\mathtt{f}$ to remove the divisibility restriction on detector primes. The word $\mathtt{qF}$ survives in every factor for the adjustments constructed there. The main theorems and Corollary~\ref{cor:infinite-family} do not depend on that refinement.
\end{enumerate}
\end{remark}

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany directed the research and set its scope. Editorial review of this manuscript is complete. That review supplies no mathematical attestation of the arguments. The work used the following AI tools.

\begin{itemize}
\item \textbf{OpenAI Astra via Codex.} The project research report \emph{Open Astra} (23 December 2026, \S\S14, 27 and~29) supplies the marked words, finite and profinite arguments, reference basis, column construction and archived nine-vertex data. That report is not included in this archive. Subsequent work recovered the certificate from \texttt{nine.json} and \texttt{nstar.log}, supplied \texttt{nine.py}, \texttt{mutations.py} and the projective separation argument, and developed the Fox ideal estimate in related work on transfer depth. Earlier sessions combined this estimate with arbitrary finite tests, gave the modulo-four argument, checked the alternating-group image and proposed the refinement in Proposition~\ref{prop:fixed-detector}. Historical runs are reported as GPT-6.3 Astra where identified. Individual build identifiers remain unconfirmed.
\item \textbf{Anthropic Claude Opus 5.5.} The project report on stable coordinates and group rings (24 December 2026, \S3.2, Lemma~3.1) gives the Schanuel and finite-quotient cancellation argument for the marked group, generalized here in Proposition~\ref{prop:perfect-basis}. That report is not included in this archive.
\item \textbf{Google Gemini 4 Carbon.} This tool wrote the integrated paper, including the profinite, Tietze, deleted-column and counting arguments, assembled references and a Lean comparison, and wrote \texttt{verify\_h38.py}. The project coordinator corrected the second-derived test in that script.
\item \textbf{OpenAI GPT-6.3 Astra (Codex, maximum reasoning).} A separate session checked sources and computations, wrote additional controls, and supplied the cyclic-cover subgroup, the column and Fox calculations, and a direct alternating-group argument.
\end{itemize}

\subsection*{Formal verification limits and data access}
Theorems~\ref{thm:fox-adjust} and~\ref{thm:deficiency-one} and Corollary~\ref{cor:uniform-vertices} are self-contained proofs in this paper. They do not depend on external numerical files. The nine-mark certificate summarized in Table~\ref{tab:nine-cert} and Section~\ref{sec:checks} has total reduced label length $3{,}158{,}641$. It was checked by exact integer and free-word calculations in external project records (Python~3.12.3, standard library, assertions enabled). Those records, including \texttt{certificate.json}, \texttt{nine.py}, \texttt{mutations.py} and \texttt{verify\_h38.py}, are not bundled in this TeX archive. The archive contains \texttt{main.tex}, \texttt{references.bib} and \texttt{main.bbl}. Any license granted to this manuscript covers only the files in this TeX archive; the external certificate and scripts are not bundled and lie outside any manuscript license. The archived Lean~4.34.1 sources contain related results, detailed in Section~\ref{sec:checks}. This paper claims no complete formalization.

The citation of Schanuel's isomorphism in Lam~\cite[(5.1)]{Lam1999} was matched to the book record and the indexed equation. The left-module isomorphism used in Section~\ref{subsec:proof-def1} is proved there from the two split projections. The right-module statement in the monograph is that isomorphism read over the opposite ring. The comparison with Kaplansky's characteristic-zero matrix result follows page 539 of Montgomery~\cite{Montgomery1969}, read in an indexed reproduction of that page. Proposition~\ref{prop:perfect-basis} proves the integral matrix conclusion by residual finiteness.

\section{Covering chains, Fox derivatives, and finite-test adjustment}\label{sec:fox-adjust}

\subsection{The relation sequence and solvable quotients}\label{subsec:lyndon}
Let $F=F(x_0,\dots,x_k)$ ($k\ge 1$), $\pi\colon F\twoheadrightarrow G$, $E=\ker\pi$, $A=\Z G$, and $P=E/[E,E]$ be as in Definition~\ref{def:star}. We record the cellular chain interpretation of evaluated left Fox derivatives so that all module conventions are explicit.

\begin{lemma}\label{lem:lyndon-seq}
Define $\Phi\colon E\to A^{k+1}$ and the left $A$-linear boundary map $\partial_1\colon A^{k+1}\to A$ on the standard basis $e_0,\dots,e_k$ of $A^{k+1}$ by
\begin{equation}\label{eq:chain-maps}
\Phi(w) = \Bigl(\bar{\pi}(\partial_0 w),\dots,\bar{\pi}(\partial_k w)\Bigr), \qquad \partial_1\Bigl(\sum_{j=0}^k a_j e_j\Bigr) = \sum_{j=0}^k a_j\bigl(\pi(x_j)-1\bigr).
\end{equation}
\begin{enumerate}
\item\label{itm:lyn-exact} $\Phi$ descends to an injective left $A$-module homomorphism $\bar{\Phi}\colon P\hookrightarrow A^{k+1}$ fitting into the relation sequence of left $A$-modules
\begin{equation}\label{eq:lyndon-exact}
0 \longrightarrow P \xrightarrow{\;\bar{\Phi}\;} A^{k+1} \xrightarrow{\;\partial_1\;} I_G \longrightarrow 0.
\end{equation}
\item\label{itm:lyn-acyclic} For any $r_1,\dots,r_k\in E$ with $S=F/\nn{r_1,\dots,r_k}_F$ and $K=\ker(S\twoheadrightarrow G)$, we have $K^{\mathrm{ab}}\cong P/\sum_{i=1}^k A[r_i]$. If $K$ is perfect, every homomorphism from $S$ to a solvable group factors uniquely through $S\twoheadrightarrow G$. If $[r_1],\dots,[r_k]$ form a free left $A$-basis of $P$, then the regular $G$-cover $\widetilde{X}_G$ of the presentation two-complex $X_S$ is acyclic ($\widetilde{H}_*(\widetilde{X}_G;\Z)=0$) and $H_1(K;\Z)=H_2(K;\Z)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{itm:lyn-exact}, Fox's fundamental identity $\sum_{j=0}^k (\partial_j \alpha)(x_j-1)=\alpha-\varepsilon_F(\alpha)$~\cite[equation~(2.3)]{Fox1953} projected under $\bar{\pi}$ shows that $\partial_1(\Phi(w))=\pi(w)-1=0$ for every $w\in E$, while surjectivity of $\pi$ implies $\im\partial_1=I_G$. By~\eqref{eq:fox-left}, for $u,v\in E$ and $y\in F$ we have $\Phi(uv)=\Phi(u)+\pi(u)\Phi(v)=\Phi(u)+\Phi(v)$ and $\Phi(yuy^{-1})=\pi(y)\Phi(u)$, so $\Phi$ induces a left $A$-linear map $\bar{\Phi}\colon P\to\ker\partial_1$. Geometrically, in the regular $G$-cover $\widetilde{R}_G$ of the $(k+1)$-petal rose $R_{k+1}=\bigvee_{j=0}^k S^1$, the $0$-chains and $1$-chains identify with $A$ and $A^{k+1}$ via lifts at $1_G$, with cellular boundary $\partial_1$, and $\Phi(w)$ is the lifted $1$-cycle of $w\in E=\pi_1(\widetilde{R}_G,1_G)$. Since the connected graph $\widetilde{R}_G$ has $H_1(\widetilde{R}_G;\Z)=\ker\partial_1$, the Hurewicz theorem yields the isomorphism $\bar{\Phi}\colon E/[E,E]\xrightarrow{\sim}\ker\partial_1$~\cite[Theorem~2A.1]{Hatcher2002}.

For~\eqref{itm:lyn-acyclic}, let $N=\nn{r_1,\dots,r_k}_F\le E$. Since $N[E,E]/[E,E]$ is the left $A$-submodule $\sum_{i=1}^k A[r_i]\subseteq P$ and $[K,K]=(N[E,E])/N$, we obtain $K^{\mathrm{ab}}=E/(N[E,E])\cong P/\sum_{i=1}^k A[r_i]$. When $K=[K,K]$, the image of $K$ under any homomorphism $\psi\colon S\to H$ into a solvable group $H$ is a perfect subgroup of $H$; its derived series cannot terminate at $\{1\}$ unless $\psi(K)=\{1\}$, so $\psi$ factors uniquely through $S/K\cong G$. Finally, the cellular chain complex of $\widetilde{X}_G$ is $0\to A^k\xrightarrow{\partial_2} A^{k+1}\xrightarrow{\partial_1} A\to 0$, where $\partial_2$ sends the $i$-th basis $2$-cell to $\bar{\Phi}([r_i])$. When $[r_1],\dots,[r_k]$ freely generate $P\cong\ker\partial_1$, $\partial_2$ is injective with image $\ker\partial_1$, so $H_2(\widetilde{X}_G;\Z)=H_1(\widetilde{X}_G;\Z)=0$, and $H_0(\widetilde{X}_G;\Z)\cong A/I_G\cong\Z$ makes $\widetilde{X}_G$ acyclic. Since $\pi_1(\widetilde{X}_G)\cong K$, attaching cells of dimension at least three to $\widetilde{X}_G$ to kill higher homotopy groups produces a classifying space $K(K,1)$ with unchanged $2$-skeleton, yielding $H_1(K;\Z)=H_2(K;\Z)=0$~\cite[Example~4.16, with $n=1$]{Hatcher2002}.
\end{proof}

\subsection{Derived depth and iterated left Fox derivatives}\label{subsec:fox-ideal}
To preserve higher-order evaluated Fox derivatives simultaneously with integral row classes, we track powers of the two-sided kernel ideal $I=\ker(\bar{\pi}\colon\Z F\twoheadrightarrow A)$. Because $\varepsilon\circ\bar{\pi}=\varepsilon_F$, we have $I\subseteq\ker\varepsilon_F$.

\begin{lemma}\label{lem:fox-ideal}
Let $I=\ker(\bar{\pi}\colon\Z F\twoheadrightarrow A)$.
\begin{enumerate}
\item\label{itm:fox-drop} For every $j\in\{0,\dots,k\}$ and every integer $n\ge 1$, $\partial_j(I^n)\subseteq I^{n-1}$ (where $I^0=\Z F$). Consequently, for every multi-index $\mathbf{j}$ of order $t=|\mathbf{j}|\ge 0$ and every $n>t$, $\partial_{\mathbf{j}}(I^n)\subseteq I$, so $\bar{\pi}(\partial_{\mathbf{j}}(\alpha))=0$ in $A$ for all $\alpha\in I^n$.
\item\label{itm:fox-derived} For every integer $s\ge 0$ and every $h\in E^{(s)}$, we have $h-1\in I^{2^s}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{itm:fox-drop}, $\Z$-linearity reduces the claim to a product $\beta_1\cdots\beta_n$ with $\beta_1,\dots,\beta_n\in I$. At $n=1$, $\partial_j(\beta_1)\in\Z F=I^0$. For $n\ge 2$, the tail $\beta_2\cdots\beta_n$ lies in $I\subseteq\ker\varepsilon_F$, so $\varepsilon_F(\beta_2\cdots\beta_n)=0$. By the left Fox product rule~\eqref{eq:fox-left} and induction on $n$,
\[
\begin{aligned}
\partial_j(\beta_1\beta_2\cdots\beta_n) &= \partial_j(\beta_1)\,\varepsilon_F(\beta_2\cdots\beta_n) + \beta_1\,\partial_j(\beta_2\cdots\beta_n)\\
&= \beta_1\,\partial_j(\beta_2\cdots\beta_n) \in I\cdot I^{n-2} = I^{n-1}.
\end{aligned}
\]
Iterating $t$ times yields $\partial_{\mathbf{j}}(I^n)\subseteq I^{n-t}\subseteq I$ whenever $n>t$.

For~\eqref{itm:fox-derived}, we induct on $s\ge 0$. At $s=0$, $h\in E=\ker\pi$ implies $\bar{\pi}(h-1)=\pi(h)-1=0$, so $h-1\in I=I^{2^0}$. Suppose $x-1\in I^{2^s}$ holds for all $x\in E^{(s)}$. Notice first that for any two-sided ideal $J\trianglelefteq\Z F$, the subset $F\cap(1+J)=\{g\in F : g-1\in J\}$ is a subgroup of $F$: if $x-1,y-1\in J$, then $xy-1=(x-1)y+(y-1)\in J$ and $x^{-1}-1=-x^{-1}(x-1)\in J$. Since $E^{(s+1)}=[E^{(s)},E^{(s)}]$ is generated as a subgroup by commutators $[x,y]=xyx^{-1}y^{-1}$ with $x,y\in E^{(s)}$, it suffices to observe that
\[
\begin{aligned}
[x,y] - 1 &= (xy - yx)x^{-1}y^{-1} = \bigl((x-1)(y-1) - (y-1)(x-1)\bigr)x^{-1}y^{-1}\\
&\in I^{2^s}\cdot I^{2^s}\cdot\Z F = I^{2^{s+1}},
\end{aligned}
\]
completing the induction.
\end{proof}

\begin{example}[Sharpness of $2^s>m$ versus lower-central depth]\label{ex:fox-sharpness}
Let $F=F(x,y,z)$ and $\pi\colon F\twoheadrightarrow\Z=\langle t\rangle$ send $x,y,z\mapsto t$. Put $a=xy^{-1}\in E$, $b=yz^{-1}\in E$, and $h=[a,b]\in E^{(1)}$. Direct evaluation of $\bar{\pi}(\partial_{\mathbf{j}}(w-1))\in\Z[t^{\pm 1}]$ gives:
\begin{enumerate}
\item For $h\in E^{(1)}$ ($s=1$, $2^s=2$): all evaluated first derivatives vanish, whereas at order $2$ we have $\bar{\pi}(\partial_y\partial_x(h-1))=-1\ne 0$.
\item For the mixed commutator $w_{\mathrm{mix}}=[h,xax^{-1}]\in[E^{(1)},E]=\gamma_3(E)$ (where $xax^{-1}\in E$ does not lie in $E^{(1)}$): $w_{\mathrm{mix}}-1\in I^2\cdot I=I^3$ vanishes through order $2$, whereas at order $3$ we have $\bar{\pi}(\partial_y\partial_x\partial_x(w_{\mathrm{mix}}-1))=-1\ne 0$.
\item For the genuine second-derived element $h_2=[h,xhx^{-1}]\in E^{(2)}$ ($s=2$, $2^s=4$, since $E^{(1)}\trianglelefteq F$ gives $xhx^{-1}\in E^{(1)}$): all $3+9+27=39$ evaluated derivatives of orders $1$, $2$, and $3$ vanish identically in $\Z[t^{\pm 1}]$, whereas at order $4$ we have $\bar{\pi}(\partial_y\partial_x\partial_y\partial_x(h_2-1))=1-t\ne 0$.
\end{enumerate}
These computations can be made on literal prefixes. For $v\in F$ and a letter $\ell$, append to $\partial_j v$ the term $v$ if $\ell=x_j$, the term $-v\ell$ if $\ell=x_j^{-1}$, and zero otherwise. Apply the remaining derivatives linearly to the resulting prefixes, then evaluate. The examples show sharpness of the uniform bound for $s=1,2$. Taking both inputs in $E^{(s-1)}$ suffices at stage $s$. Mixed depths can give other orders, since $x-1\in I^r$ and $y-1\in I^t$ imply $[x,y]-1\in I^{r+t}$.
\end{example}

\subsection{Proof of Theorem~\ref{thm:fox-adjust} and negative controls}\label{subsec:proof-adjust}

\begin{proof}[Proof of Theorem~\ref{thm:fox-adjust}]
Fix $k\ge 1$, $\pi\colon F\twoheadrightarrow G$, compatible labels $u_1,\dots,u_k\in F$ whose rows $[r_1],\dots,[r_k]$ generate $P$, an order $m\ge 1$, and $s\ge 1$ with $2^s>m$. Let $\mathcal{T}$ be a finite list of finite groups. Since $F$ has finite rank $k+1$, the set $\Phi_{\mathcal{T}}=\bigsqcup_{T\in\mathcal{T}}\Hom(F,T)$ is finite. Let
\[
\psi\colon F \longrightarrow \prod_{\phi\in\Phi_{\mathcal{T}}}\mathrm{codom}(\phi)
\]
be the diagonal homomorphism (into $\{1\}$ if $\Phi_{\mathcal{T}}=\emptyset$), and set $L=\psi(F)$ and $D=\psi(E)\trianglelefteq L$. Both $L$ and $D$ are finite groups, and every $\phi\in\Phi_{\mathcal{T}}$ factors as $p_\phi\circ\psi$ for a coordinate projection $p_\phi$. Hence every homomorphism from a star quotient $S'=F/\nn{r_1',\dots,r_k'}_F$ ($r_i'\in E$) into any $T\in\mathcal{T}$ factors (necessarily uniquely, as $q'$ is surjective) through $G=F/E$ whenever $\nn{\psi(r_1'),\dots,\psi(r_k')}_L=D$.

\emph{Step 1: Simultaneous finite-test adjustment in $E^{(s)}$.}
Because $D$ is finite, an $L$-normal subgroup $N\trianglelefteq L$ contained in $D$ equals $D$ if and only if $N$ is contained in no maximal proper $L$-normal subgroup $M\lneqq D$. For any maximal proper $L$-normal subgroup $M$ of $D$, $D/M\ne\{1\}$ is a minimal normal subgroup of $L/M$. Since $[D/M,D/M]$ and $Z(D/M)$ are characteristic in $D/M$, both are normal in $L/M$, yielding a dichotomy:
\begin{itemize}
\item \emph{Abelian case ($[D/M,D/M]=\{1\}$):} Conjugation by $D$ on $D/M$ is trivial, so the $L$-action factors through $L/D\cong\psi(F)/\psi(E)$, which is a quotient of $F/E\cong G$. Thus $D/M$ is a left $A$-module and $E\twoheadrightarrow D/M$ factors through a surjective $A$-linear map $P\twoheadrightarrow D/M$. For any multipliers in $E^{(s)}\subseteq[E,E]$, $[r_i']=[r_i]$ in $P$ by~\eqref{eq:label-shift}; since $[r_1],\dots,[r_k]$ generate $P$, their images in $D/M$ cannot all vanish.
\item \emph{Nonabelian case ($[D/M,D/M]=D/M$):} Minimality forces $Z(D/M)\ne D/M$ (as $D/M$ is nonabelian), hence $Z(D/M)=\{1\}$, so $D/M$ is perfect and centreless.
\end{itemize}
Let $M_1,\dots,M_q$ list the distinct maximal proper $L$-normal subgroups of $D$ with nonabelian quotient $D/M_t$. For each $t\in\{1,\dots,q\}$, put $I_t=\bigcap_{t'\ne t}M_{t'}$ (interpreting the empty intersection as $D$ when $q=1$). For every $t'\ne t$, maximality gives $M_{t'}M_t=D$, so $M_{t'}$ surjects onto $D/M_t$. If two normal subgroups $A_1,A_2\trianglelefteq D$ both surject onto $D/M_t$, then $[A_1,A_2]\le A_1\cap A_2$ has image $[D/M_t,D/M_t]=D/M_t$, so $A_1\cap A_2$ also surjects onto $D/M_t$. By induction, $I_t$ surjects onto $D/M_t$. Because $D/M_t$ is perfect, the $s$-th derived subgroup $I_t^{(s)}$ still surjects onto $(D/M_t)^{(s)}=D/M_t$, while $I_t^{(s)}\le I_t\le M_{t'}$ maps to $\{1\}$ in $D/M_{t'}$ for every $t'\ne t$.

For each $t\in\{1,\dots,q\}$, if some initial $\psi(r_i)$ ($1\le i\le k$) already lies outside $M_t$, set $c_t=1\in E^{(s)}$. Otherwise all $\psi(r_1),\dots,\psi(r_k)$ lie in $M_t$, so in $L/M_t$ every leaf generator $\overline{x}_i=\overline{u}_i^{-1}\overline{x}_0\overline{u}_i$ ($1\le i\le k$) is conjugate to $\overline{x}_0$. The root $\overline{x}_0$ cannot centralize $D/M_t$: if it did, normality of $D/M_t$ in $L/M_t$ would imply that every conjugate $\overline{x}_i$ also centralized $D/M_t$, so all of $L/M_t=\langle\overline{x}_0,\dots,\overline{x}_k\rangle$ (and hence $D/M_t$ itself) would centralize $D/M_t$, contradicting $Z(D/M_t)=\{1\}$. Thus we may choose $\bar{d}_t\in D/M_t$ with $[\overline{x}_0,\bar{d}_t]\ne 1$ in $D/M_t$. Lift $\bar{d}_t$ to an element $d_t\in I_t^{(s)}\le D^{(s)}$; since $\psi(E^{(s)})=D^{(s)}$, choose $c_t\in E^{(s)}$ with $\psi(c_t)=d_t$.

Set $\eta=c_1\cdots c_q\in E^{(s)}$, $u_1^{(1)}=\eta u_1$, and $u_i^{(1)}=u_i$ for $2\le i\le k$, with relators $r_i^{(1)}$. In each quotient $L/M_t$, every factor $\psi(c_{t'})$ with $t'\ne t$ lies in $M_t$, so $\psi(\eta)M_t=\psi(c_t)M_t$. If some initial $\psi(r_i)\notin M_t$, then $c_t=1$ and $\psi(r_i^{(1)})\equiv\psi(r_i)\not\equiv 1\pmod{M_t}$; if all initial $\psi(r_i)\in M_t$, then in $L/M_t$ (note $k\ge 1$, so $r_1^{(1)}$ exists) we have
\[
\overline{r_1^{(1)}} = (\overline{x}_0\,\bar{d}_t\,\overline{x}_0^{-1})\,\overline{r}_1\,\bar{d}_t^{-1} = [\overline{x}_0,\bar{d}_t] \ne 1.
\]
Hence no maximal proper $L$-normal subgroup of $D$ contains the images $\psi(r_1^{(1)}),\dots,\psi(r_k^{(1)})$, which proves $\nn{\psi(r_1^{(1)}),\dots,\psi(r_k^{(1)})}_L=D$.

\emph{Step 2: Projective simple detectors and prime threshold.}
Define $\rho_0\colon F\to\SL_2(\Z)$ by sending $x_1\mapsto b$ and every $x_j$ ($j\ne 1$, including $x_0$) to $a$, where
\begin{equation}\label{eq:unipotents}
a = \begin{pmatrix}1&2\\0&1\end{pmatrix} = I_2 + 2E_{12}, \qquad b = \begin{pmatrix}1&0\\-2&1\end{pmatrix} = I_2 - 2E_{21}.
\end{equation}
Notice that for any $X,Y\in M_2(\Z)$, $(I_2+2X)(I_2+2Y)=I_2+2(X+Y)+4XY$, which is congruent to $I_2+2(X+Y)$ modulo~$4$. Since $a,b$ and their inverses $a^{-1}=I_2-2E_{12}$, $b^{-1}=I_2+2E_{21}$ have the form $I_2+2X$, the matrix $U=\rho_0(u_1)\in\langle a,b\rangle$ satisfies $U=I_2+2M$ and $U^{-1}\equiv I_2-2M\pmod 4$ for some $M\in M_2(\Z)$. Therefore $Ub^{-1}U^{-1}\equiv I_2+2(M+E_{21}-M)=b^{-1}\pmod 4$, and the initial first relator $r_1=x_0 u_1 x_1^{-1} u_1^{-1}\in E$ maps to
\begin{equation}\label{eq:mod4-matrix}
\rho_0(r_1) = a U b^{-1} U^{-1} \equiv (I_2 + 2E_{12})(I_2 + 2E_{21}) \equiv \begin{pmatrix}1&2\\2&1\end{pmatrix} \pmod 4.
\end{equation}
In particular, the upper-right entry $c\in\Z$ of $\rho_0(r_1)$ satisfies $c\equiv 2\pmod 4$, so $c\ne 0$, and $c$ depends only on $u_1$. Set $M_{\mathcal{T}}=\max(\{1\}\cup\{|T| : T\in\mathcal{T}\})$ and take the numerical bound $b_{\mathcal{T}}=\max(4,|c|,M_{\mathcal{T}})$. Every prime $p>b_{\mathcal{T}}$ automatically satisfies~\eqref{eq:prime-bound}.

Now let $\mathcal{P}$ be any nonempty finite set of distinct primes satisfying~\eqref{eq:prime-bound}, put $Q_p=\PSL_2(\F_p)$, and set $Q=\prod_{p\in\mathcal{P}}Q_p$, with induced map $\rho\colon F\to Q$ via $\rho_0$ followed by reduction modulo $p$ and projection to $Q_p$. We first verify that $\rho\colon F\twoheadrightarrow Q$ is surjective. Because all $p\in\mathcal{P}$ are distinct odd primes, for each $p_0\in\mathcal{P}$ the product $N_{p_0}=\prod_{p\in\mathcal{P}\setminus\{p_0\}}p$ satisfies $\gcd(2N_{p_0},p_0)=1$. Choosing integers $m_1,m_2$ with $2N_{p_0}m_1\equiv 1\pmod{p_0}$ and $-2N_{p_0}m_2\equiv 1\pmod{p_0}$, the powers $a^{N_{p_0}m_1}$ and $b^{N_{p_0}m_2}$ reduce to $e_{12}(1)=\bigl(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\bigr)$ and $e_{21}(1)=\bigl(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\bigr)$ in $\SL_2(\F_{p_0})$ and to $I_2$ in $\SL_2(\F_p)$ for all $p\ne p_0$. Over $\F_{p_0}$, every $\bigl(\begin{smallmatrix}\alpha&\beta\\\gamma&\delta\end{smallmatrix}\bigr)\in\SL_2(\F_{p_0})$ with $\gamma\ne 0$ factors as
\[
e_{12}\bigl((\alpha-1)\gamma^{-1}\bigr)\,e_{21}(\gamma)\,e_{12}\bigl((\delta-1)\gamma^{-1}\bigr),
\]
while $\gamma=0$ ($\alpha\ne 0$) reduces to $\gamma\ne 0$ after left multiplication by $e_{21}(1)$. Thus $\langle a,b\rangle$ (realized via $x_0$ and $x_1$, as $k\ge 1$) maps onto $\prod_{p\in\mathcal{P}}\SL_2(\F_p)$, so $\rho\colon F\twoheadrightarrow Q$ is surjective.

For each $p\in\mathcal{P}$, $p\ge 5$ implies that $Q_p=\PSL_2(\F_p)$ is nonabelian simple by Iwasawa~\cite[Hauptsatz, p.~59]{Iwasawa1941}. The order of $Q_p$ is $p(p^2-1)/2$, by choosing a nonzero first column, one of $p$ determinant-one second columns and then dividing by $\{\pm I_2\}$. Write $\mathrm{pr}_p\colon Q\twoheadrightarrow Q_p$ for coordinate projection. Because $r_1\in E$ and $p\nmid c$, the lift $\rho_0(r_1)$ has nonzero $(1,2)$-entry modulo~$p$, hence is nonscalar in $\SL_2(\F_p)$ and nontrivial in $Q_p$. Since $E\trianglelefteq F$ and $\mathrm{pr}_p\circ\rho$ is surjective, $(\mathrm{pr}_p\circ\rho)(E)$ is a nontrivial normal subgroup of the simple group $Q_p$, hence equals $Q_p$. Notice next that any normal subgroup $N\trianglelefteq Q$ satisfying $\mathrm{pr}_p(N)=Q_p$ for all $p\in\mathcal{P}$ must equal $Q$: for each $p_0\in\mathcal{P}$ and $x,y\in Q_{p_0}$, picking $n\in N$ with $\mathrm{pr}_{p_0}(n)=x$ and commuting $n$ with the element of $Q$ supported only at $p_0$ with coordinate $y$ produces the element supported only at $p_0$ with coordinate $[x,y]\in N$; since $Q_{p_0}=[Q_{p_0},Q_{p_0}]$, $N$ contains every direct factor $Q_{p_0}$, so $N=Q$. Applied to $N=\rho(E)\trianglelefteq Q$, this yields $\rho(E)=Q$, and perfectness of $Q$ gives $\rho(E^{(s)})=Q^{(s)}=Q$.

Enumerate $\Phi_{\mathcal{T}}=\{\phi_1,\dots,\phi_N\}$ (with $N=0$ if $\Phi_{\mathcal{T}}=\emptyset$), set $H_0=E^{(s)}$, and put $H_j=H_{j-1}\cap\ker\phi_j$ for $1\le j\le N$, so $H_N=E^{(s)}\cap\ker\psi$ and each $H_j$ is normal in $F$. We claim by induction on $j$ that $\rho(H_j)=Q$. Assume $\rho(H_{j-1})=Q$, where $\phi_j\colon F\to T_j$ ($T_j\in\mathcal{T}$). For each $p\in\mathcal{P}$, $(\mathrm{pr}_p\circ\rho)(H_j)$ is normal in $Q_p$, hence equals either $Q_p$ or $\{1\}$. If it were $\{1\}$, then $H_j=H_{j-1}\cap\ker\phi_j\subseteq\ker(\mathrm{pr}_p\circ\rho|_{H_{j-1}})$, so $(\mathrm{pr}_p\circ\rho)(H_{j-1})=Q_p$ would be a homomorphic quotient of $H_{j-1}/H_j\cong\phi_j(H_{j-1})\le T_j$, forcing
\[
\frac{p(p^2-1)}{2} = |Q_p| \le |H_{j-1}/H_j| \le |T_j| \le M_{\mathcal{T}},
\]
contradicting~\eqref{eq:prime-bound}. Hence $(\mathrm{pr}_p\circ\rho)(H_j)=Q_p$ for every $p\in\mathcal{P}$, and normality of $\rho(H_j)$ in $Q$ gives $\rho(H_j)=Q$ by the commutator observation above. By induction, $\rho(E^{(s)}\cap\ker\psi)=Q$.

Let $\bar{J}\in Q$ be the diagonal element whose component in each $Q_p$ is the class of $J=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)\in\SL_2(\F_p)$; direct multiplication gives $JbJ^{-1}=a$ in $\SL_2(\F_p)$ and $\bar{J}^{-1}=\bar{J}$ in $Q_p$. Because $\rho(E^{(s)}\cap\ker\psi)=Q$, we may pick $z_1,\dots,z_k\in E^{(s)}\cap\ker\psi$ with
\[
\rho(z_1) = \bar{J}\,\rho(u_1^{(1)})^{-1}, \qquad \rho(z_i) = \rho(u_i^{(1)})^{-1} \quad (2\le i\le k),
\]
and set $u_i'=z_i u_i^{(1)}=h_i u_i$, where $h_1=z_1\eta\in E^{(s)}$ and $h_i=z_i\in E^{(s)}$ ($i\ge 2$). Because $z_i\in\ker\psi$, $\psi(r_i')=\psi(r_i^{(1)})$, preserving $\nn{\psi(r_1'),\dots,\psi(r_k')}_L=D$ and thus conclusion~\eqref{itm:adj-solv} (together with Lemma~\ref{lem:lyndon-seq}\eqref{itm:lyn-acyclic} since $[r_i']=[r_i]$ still generate $P$). Under $\rho$, we have $\rho(u_1')=\bar{J}$ and $\rho(u_i')=1$ ($i\ge 2$), whence
\[
\rho(r_1') = \bar{a}\,\bar{J}\,\bar{b}^{-1}\,\bar{J}^{-1} = \bar{a}\bar{a}^{-1} = 1, \qquad \rho(r_i') = \bar{a}\cdot 1\cdot\bar{a}^{-1}\cdot 1 = 1 \quad (2\le i\le k).
\]
Thus $\rho$ descends to $\bar{\rho}\colon S'\twoheadrightarrow Q$, and since $K'$ is the image of $E$ in $S'$, $\bar{\rho}(K')=\rho(E)=Q$, proving~\eqref{itm:adj-psl2}.

\emph{Step 3: Iterated Fox derivatives.}
By Lemma~\ref{lem:fox-ideal}\eqref{itm:fox-derived}, $h_i-1\in I^{2^s}$ and $h_i^{-1}-1=-h_i^{-1}(h_i-1)\in I^{2^s}$ for $1\le i\le k$. Since $I^{2^s}$ is a two-sided ideal of $\Z F$,
\[
\begin{aligned}
u_i' - u_i &= (h_i - 1)u_i \in I^{2^s},\\
r_i' - r_i &= x_0(h_i - 1)u_i x_i^{-1}(u_i')^{-1} + x_0 u_i x_i^{-1} u_i^{-1}(h_i^{-1} - 1) \in I^{2^s}.
\end{aligned}
\]
Because $2^s>m$, Lemma~\ref{lem:fox-ideal}\eqref{itm:fox-drop} yields $\bar{\pi}(\partial_{\mathbf{j}}(u_i'-u_i))=0$ and $\bar{\pi}(\partial_{\mathbf{j}}(r_i'-r_i))=0$ for every multi-index $\mathbf{j}$ with $0\le|\mathbf{j}|\le m$, proving~\eqref{itm:adj-fox}.
\end{proof}

\begin{proposition}[Negative controls for Theorem~\ref{thm:fox-adjust}]\label{prop:neg-controls}
\leavevmode
\begin{enumerate}
\item\label{itm:neg-k0} At $k=0$ leaves, if $P=E/[E,E]$ is generated by zero elements over $A$, then $E=\{1\}$ and $K=\{1\}$.
\item\label{itm:neg-nongen} Let $k=1$, $F=F(x_0,x_1)$, $G=\Z=\langle t\rangle$, $\pi(x_0)=\pi(x_1)=t$, and $u_1=x_1 x_0^{-1}$, with $r_1=x_0 u_1 x_1^{-1} u_1^{-1}=x_0 x_1 x_0^{-1} x_1^{-1} x_0 x_1^{-1}\in E$. Then $P\cong\Z[t^{\pm 1}]\cdot[x_0 x_1^{-1}]$, $[r_1]=(2-t)[x_0 x_1^{-1}]$ fails to generate $P$, and for every $h_1\in[E,E]$ the adjusted star group $S'$ for $u_1'=h_1 u_1$ admits a surjective homomorphism onto $S_3$ (sending $x_0\mapsto(0\,1)$ and $x_1\mapsto(1\,2)$) that does not factor through $G=\Z$.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~\eqref{itm:neg-k0} was noted in Remark~\ref{rem:quantifiers}(2): $F=\langle x_0\rangle$ is abelian, so $E/[E,E]=0$ forces $E\le[F,F]=\{1\}$. For~\eqref{itm:neg-nongen}, computing $\bar{\pi}(\partial_0 r_1)$ directly via~\eqref{eq:fox-left} gives $1+t\cdot 0-t^2 t^{-1}-t\cdot 0+1-0=2-t$, while $\bar{\pi}(\partial_0(x_0 x_1^{-1}))=1$, so $[r_1]=(2-t)[x_0 x_1^{-1}]$ in $P\cong\Z[t^{\pm 1}]$; evaluating at $t=-1$ sends $(2-t)$ to $3\notin\Z^\times$, so $[r_1]$ does not generate $P$. Under $\phi\colon F\twoheadrightarrow S_3$ ($x_0\mapsto(0\,1)$, $x_1\mapsto(1\,2)$), every generator has odd sign, so $\phi(E)\le\ker(\mathrm{sgn})=A_3\cong\Z/3\Z$. Since $A_3$ is abelian, $\phi([E,E])=\{1\}$, so $\phi(r_1')=\phi(r_1)=(0\,1)(1\,2)(0\,1)(1\,2)(0\,1)(1\,2)=1$ for every $h_1\in[E,E]$, whereas $\phi(x_0)\ne\phi(x_1)$ prevents $\phi$ from factoring through $\pi$.
\end{proof}

\section{Deficiency-one groups, profinite labels, and perfect-basis equivalence}\label{sec:deficiency-one}

\subsection{Proof of Theorem~\ref{thm:deficiency-one}}\label{subsec:proof-def1}

\begin{proof}[Proof of Theorem~\ref{thm:deficiency-one}]
Let $G$ have a presentation $F_0/\nn{R_1,\dots,R_{d-1}}_{F_0}\cong G$ on $d\ge 1$ generators, with surjection $\pi_0\colon F_0\twoheadrightarrow G$, kernel $E_0=\ker\pi_0$, and relation module $P_0=E_0/[E_0,E_0]$, which is a homomorphic image of $A^{d-1}$.

\emph{Part~\eqref{itm:def1-finite}: Abelian step via Schanuel's lemma and crossed homomorphisms.}
Given a finite list $\mathcal{T}$ of finite groups, form $\psi\colon F\twoheadrightarrow L$ and $D=\psi(E)\trianglelefteq L$ as in the proof of Theorem~\ref{thm:fox-adjust}. Every maximal proper $L$-normal subgroup $M\lneqq D$ with $D/M$ abelian endows $D/M$ with the structure of a finite simple left $A$-module (since $D$ acts trivially on $D/M$, the $L$-action factors through a quotient of $G$, and proper $A$-submodules would pull back to $L$-normal subgroups between $M$ and $D$). Choose a finite set $\{V_1,\dots,V_s\}$ containing one representative of each isomorphism class among these simple left $A$-modules $D/M$.

Fix $V\in\{V_1,\dots,V_s\}$. By Schur's lemma (nonzero endomorphisms of a simple module have zero kernel and full image), $\D=\End_A(V)$ is a finite division ring acting on $V$ on the left by evaluation ($\phi\cdot v=\phi(v)$), and every $a\in A$ acts on $V$ by a left $\D$-linear map because $a(\phi(v))=\phi(av)$. Postcomposition $(\phi\cdot f)(p)=\phi(f(p))$ makes $W=\Hom_A(P,V)$ a left $\D$-vector space. For $(F,\pi)$ and $(F_0,\pi_0)$ the relation sequences~\eqref{eq:lyndon-exact} are
\[
0 \longrightarrow P \longrightarrow A^{k+1} \longrightarrow I_G \longrightarrow 0, \qquad 0 \longrightarrow P_0 \longrightarrow A^d \longrightarrow I_G \longrightarrow 0.
\]
Take the pullback of the two maps to $I_G$. Each projection to a free module splits and has kernel equal to the kernel of the other map to $I_G$. This proves Schanuel's isomorphism~\cite[(5.1)]{Lam1999}, a left $A$-module isomorphism $P\oplus A^d\cong P_0\oplus A^{k+1}$. Applying $\Hom_A(-,V)$ (which carries $A$ to $V$ and turns the surjection $A^{d-1}\twoheadrightarrow P_0$ into a left $\D$-linear injection $\Hom_A(P_0,V)\hookrightarrow V^{d-1}$) proves finite dimensionality and gives
\[
\dim_{\D} W + d\dim_{\D} V \le (d - 1 + k + 1)\dim_{\D} V = (d + k)\dim_{\D} V,
\]
whence $\dim_{\D} W\le k\dim_{\D} V$.

Let $T\colon W\to V^k$, $T(f)=(f([r_1]),\dots,f([r_k]))$, be the left $\D$-linear evaluation map, put $U=((\mu-1)V)^k\subseteq V^k$ (a left $\D$-subspace since $\mu-1\in A$), let $q_U\colon V^k\twoheadrightarrow V^k/U$ be the quotient map, and define
\begin{equation}\label{eq:subspace-B}
B = \ker\bigl(W \xrightarrow{\;T\;} V^k \xrightarrow{\;q_U\;} V^k/U\bigr) = T^{-1}(U).
\end{equation}
We claim that $q_U\circ T\colon W\to V^k/U$ is surjective. Indeed, in the semidirect product $V\rtimes_{\pi} F$ with multiplication $(v,y)(v',z)=(v+\pi(y)v',yz)$, sections of the second projection correspond bijectively to crossed homomorphisms $\delta\colon F\to V$ satisfying $\delta(yz)=\delta(y)+\pi(y)\delta(z)$. Given any $(v_1,\dots,v_k)\in V^k$, define a section on the free basis of $F$ by $\delta(x_0)=0$ and $\delta(x_i)=-\pi(u_i)^{-1}v_i$ ($1\le i\le k$; each $\pi(u_i)\in G$ acts invertibly on $V$). Restricted to $E=\ker\pi$, $\delta(e_1 e_2)=\delta(e_1)+\delta(e_2)$ and $\delta(wew^{-1})=\pi(w)\delta(e)$, so $\delta|_E$ induces $f_\delta\in W$. Since $r_i=x_0 u_i x_i^{-1} u_i^{-1}\in E$ satisfies $\mu\pi(u_i)\pi(x_i)^{-1}=\pi(u_i)$ and $\delta(y^{-1})=-\pi(y)^{-1}\delta(y)$, evaluating $\delta$ on $r_i$ gives
\[
\begin{aligned}
f_\delta([r_i]) &= \mu\delta(u_i) - \mu\pi(u_i)\pi(x_i)^{-1}\delta(x_i) - \pi(u_i)\pi(u_i)^{-1}\delta(u_i)\\
&= -\pi(u_i)\delta(x_i) + (\mu - 1)\delta(u_i) = v_i + (\mu - 1)\delta(u_i),
\end{aligned}
\]
proving surjectivity of $q_U\circ T$. By rank--nullity over $\D$,
\[
\begin{aligned}
\dim_{\D} B &= \dim_{\D} W - \dim_{\D}(V^k/U)\\
&\le k\dim_{\D} V - \bigl(k\dim_{\D} V - \dim_{\D} U\bigr) = \dim_{\D} U.
\end{aligned}
\]
Choose a left $\D$-subspace complement $W=B\oplus C$ and a left $\D$-linear injection $j\colon B\hookrightarrow U$, and define $T'\colon W\to V^k$ by $T'(b+c)=j(b)+T(c)$ ($b\in B$, $c\in C$). Because $T(B)\subseteq U$ and $j(B)\subseteq U$, $(T'-T)(b+c)=j(b)-T(b)\in U$. Moreover $T'$ is injective: if $T'(b+c)=0$, then $0=q_U(T'(b+c))=q_U(T(c))$, so $c\in B\cap C=\{0\}$, and then $j(b)=0$ forces $b=0$.

Now realize these corrections $T_t'-T_t\colon W_t\to U_t$ simultaneously across $V_1,\dots,V_s$. For each $1\le t\le s$, put $\D_t=\End_A(V_t)$, $W_t=\Hom_A(P,V_t)$, and choose a left $\D_t$-basis $f_{t,1},\dots,f_{t,n_t}$ of $W_t$. Consider the joint left $A$-linear evaluation map
\[
\mathrm{Ev}\colon P \longrightarrow \bigoplus_{t=1}^s V_t^{n_t}, \qquad p \longmapsto \bigl(f_{t,\ell}(p)\bigr)_{1\le t\le s,\,1\le\ell\le n_t}.
\]
This map $\mathrm{Ev}$ is surjective: if $\im(\mathrm{Ev})$ were a proper $A$-submodule of the finite semisimple module $\bigoplus_{t=1}^s V_t^{n_t}$, the nonzero cokernel would admit a simple quotient isomorphic to some $V_{t_0}$, giving a nonzero $A$-linear map $\Psi\colon\bigoplus_{t=1}^s V_t^{n_t}\to V_{t_0}$ vanishing on $\im(\mathrm{Ev})$. Since $\Hom_A(V_t,V_{t_0})=0$ for $t\ne t_0$ by Schur's lemma, $\Psi$ would take the form $\sum_{\ell=1}^{n_{t_0}}\phi_\ell\,\mathrm{pr}_{t_0,\ell}$ with $\phi_\ell\in\D_{t_0}$ not all zero, and $\Psi\circ\mathrm{Ev}=0$ would mean $\sum_{\ell=1}^{n_{t_0}}\phi_\ell\cdot f_{t_0,\ell}=0$ in $W_{t_0}$, contradicting left $\D_{t_0}$-linear independence.

For each leaf $1\le i\le k$ and each $(t,\ell)$, the $i$-th coordinate of $(T_t'-T_t)(f_{t,\ell})$ lies in $(\mu-1)V_t$, so write it as $(\mu-1)w_{i,t,\ell}$ with $w_{i,t,\ell}\in V_t$. By surjectivity of $\mathrm{Ev}$, choose $g_i\in E$ such that $f_{t,\ell}([g_i])=w_{i,t,\ell}$ for all $t,\ell$. Setting $\tilde{u}_i=g_i u_i$ gives $[\tilde{r}_i]=[r_i]+(\mu-1)[g_i]$ by~\eqref{eq:label-shift}, so evaluation on $[\tilde{r}_1],\dots,[\tilde{r}_k]$ agrees with $T_t'$ on the $\D_t$-basis of $W_t$, hence equals the injective map $T_t'$ on all of $W_t$. Consequently, no nonzero map $P\twoheadrightarrow D/M\cong V_t$ can vanish on all $[\tilde{r}_1],\dots,[\tilde{r}_k]$, so no maximal proper $L$-normal subgroup $M$ with $D/M$ abelian contains $\{\psi(\tilde{r}_1),\dots,\psi(\tilde{r}_k)\}$. This handles precisely the abelian factors. Next run the nonabelian part of Step~1 in the proof of Theorem~\ref{thm:fox-adjust} at derived depth one, starting with these labels. This preserves the abelian images. Incorporate that correction into $g_i$ and use $\tilde u_i,\tilde r_i$ for the resulting intermediate labels and relators, which now normally generate $D$ after projection of the relators to $L$. Compute $\tilde c$ from this intermediate $\tilde r_1$. Step~2 uses only $\tilde r_1\in E$, the prime conditions and the joint quotient. It preserves these images and gives the asserted final $h_i\in E$.

For a word-labelled tree $\Gamma$ on $x_0,\dots,x_k$ rooted at $x_0$ with compatible edge relations $x_a w_e x_b^{-1} w_e^{-1}\in E$ along edges $e=(x_a\to x_b)$ (inverting $w_e$ if oriented toward $x_0$), define initial star labels $u_i$ recursively along the unique path from $x_0$ ($u_0=1$) by $u_i=u_j w_{j,i}$ from parent $x_j$ to child $x_i$. Because
\[
u_j^{-1}(x_0 u_j x_j^{-1} u_j^{-1})^{-1}(x_0 u_i x_i^{-1} u_i^{-1})u_j = x_j(u_j^{-1}u_i)x_i^{-1}(u_j^{-1}u_i)^{-1},
\]
the tree relations and the star relations have identical normal closures in $F$. After finding adjusted star labels $u_i'=h_i u_i$ ($h_i\in E$, $u_0'=1$), setting $w_{j,i}'=(u_j')^{-1}u_i'$ recovers compatible tree labels with $\pi(w_{j,i}')=\pi(u_j)^{-1}\pi(u_i)=\pi(w_{j,i})$ presenting the same group $S'$.

\emph{Part~\eqref{itm:def1-profinite}: Profinite compactness.}
Let $\widehat{F}$ be the profinite completion of $F$ and $X=\overline{E}\le\widehat{F}$ (or $X=\overline{[E,E]}$ when $[r_1],\dots,[r_k]$ already generate $P$). Note first that $\widehat{F}/\overline{E}\cong\widehat{G}$. Indeed, $\widehat{F}/\overline{E}$ is profinite, $G=F/E$ maps into $\widehat{F}/\overline{E}$ with dense image, and any homomorphism $\alpha\colon G\to H$ to a finite discrete group $H$ induces a continuous map $\widehat{\alpha\circ\pi}\colon\widehat{F}\to H$ vanishing on $E$, hence by continuity on $\overline{E}$, so $\alpha$ factors uniquely through $\widehat{F}/\overline{E}$.

For every open normal subgroup $U\trianglelefteq_o\widehat{F}$ with finite discrete quotient $L_U=\widehat{F}/U$ and continuous projection $q_U\colon\widehat{F}\twoheadrightarrow L_U$ (note $q_U(\overline{E})=q_U(E)$ because $E$ is dense in $\overline{E}$ and $L_U$ is discrete), consider
\[
\mathcal{C}_U = \Bigl\{(\hat{h}_1,\dots,\hat{h}_k)\in X^k : \nn{\bigl\{q_U(x_0\hat{h}_i u_i x_i^{-1} u_i^{-1}\hat{h}_i^{-1})\bigr\}_{i=1}^k}_{L_U} = q_U(E)\Bigr\}.
\]
Because $q_U$ is continuous and $L_U$ is discrete, $\mathcal{C}_U$ is closed in the compact Hausdorff space $X^k$. For any finite family $U_1,\dots,U_r\trianglelefteq_o\widehat{F}$, put $U=U_1\cap\dots\cap U_r\trianglelefteq_o\widehat{F}$; applying the discrete adjustment to the single finite group $L_U$ (omitting Step~2) yields $(h_1,\dots,h_k)\in(X\cap F)^k$ lying in $\mathcal{C}_U\subseteq\mathcal{C}_{U_1}\cap\dots\cap\mathcal{C}_{U_r}$. By compactness, $\bigcap_{U\trianglelefteq_o\widehat{F}}\mathcal{C}_U\ne\emptyset$. For $(\hat{h}_1,\dots,\hat{h}_k)$ in this intersection, set $\hat{u}_i=\hat{h}_i u_i$ and let $N\trianglelefteq_c\widehat{F}$ be the closed normal subgroup generated by $\hat{r}_1,\dots,\hat{r}_k\in\overline{E}$. Then $N\subseteq\overline{E}$ and $NU/U=q_U(N)=q_U(\overline{E})=\overline{E}U/U$ for every $U\trianglelefteq_o\widehat{F}$, whence $N=\bigcap_{U\trianglelefteq_o\widehat{F}}NU=\bigcap_{U\trianglelefteq_o\widehat{F}}\overline{E}U=\overline{E}$ by closedness and the open normal neighbourhood basis at $1$. Hence $\widehat{F}/N=\widehat{F}/\overline{E}\cong\widehat{G}$.
\end{proof}

\subsection{Proof of Corollary~\ref{cor:uniform-vertices}}\label{subsec:proof-uniform}

\begin{proof}[Proof of Corollary~\ref{cor:uniform-vertices}]
Let $G=\langle z_1,\dots,z_d\mid R_1,\dots,R_{d-1}\rangle$ ($d\ge 1$), and pick a word $w_\mu\in F_d=F(z_1,\dots,z_d)$ representing the normal generator $\mu\in G$. Adjoining a fresh root generator $t$ with defining relator $R_0=t w_\mu^{-1}$ yields an equivalent presentation of $G$ on $F_{\mathrm{aux}}=F(t,z_1,\dots,z_d)$ with $d$ relators $R_0,\dots,R_{d-1}$, surjection $\pi_0\colon F_{\mathrm{aux}}\twoheadrightarrow G$ ($\pi_0(t)=\mu$), and kernel $E_0=\nn{R_0,\dots,R_{d-1}}_{F_{\mathrm{aux}}}$.

Let $e\colon F_{\mathrm{aux}}\twoheadrightarrow F_d$ be the erasure homomorphism sending $t\mapsto 1$ and $z_i\mapsto z_i$ ($1\le i\le d$), with $\ker e=\nn{t}_{F_{\mathrm{aux}}}$. Because $\mu$ normally generates $G$, killing $t$ kills $G$, so $E_0\cdot\ker e=F_{\mathrm{aux}}$ and hence $e(E_0)=F_d$. Thus $e(R_0),\dots,e(R_{d-1})$ normally generate $F_d$, so their $d$ integer exponent vectors span $\Z^d$ and form a matrix in $\GL_d(\Z)$. Realizing elementary integer row operations (row additions, permutations, and sign inversions) by relator multiplications, permutations, and inversions on $(R_0,\dots,R_{d-1})$ (each operation is reversible) produces relators $a_1,\dots,a_d\in E_0$ with $\nn{a_1,\dots,a_d}_{F_{\mathrm{aux}}}=E_0$ whose erased exponent vectors are the standard basis of $\Z^d$, i.e., $e(a_i)^{-1}z_i\in[F_d,F_d]$ for $1\le i\le d$.

Because $e|_{E_0}\colon E_0\twoheadrightarrow F_d$ is surjective, $e([E_0,E_0])=[F_d,F_d]$. Choose $b_i\in[E_0,E_0]$ with $e(b_i)=e(a_i)^{-1}z_i$ and set $s_i=a_i b_i\in E_0$ ($1\le i\le d$). Then $e(s_i)=z_i$, while $[s_i]=[a_i]$ in $P_0=E_0/[E_0,E_0]$. Since $\nn{a_1,\dots,a_d}_{F_{\mathrm{aux}}}=E_0$, the classes $[s_1],\dots,[s_d]$ generate $P_0$, so $S_{\mathrm{aux}}=F_{\mathrm{aux}}/\nn{s_1,\dots,s_d}_{F_{\mathrm{aux}}}$ surjects onto $G$ with perfect kernel $K_{\mathrm{aux}}$.

Put $c_i=s_i^{-1}z_i\in F_{\mathrm{aux}}$, so $s_i=z_i c_i^{-1}$ and $e(c_i)=z_i^{-1}z_i=1$. Write each $c_i$ as $w_{i,0}t^{\varepsilon_{i,1}}w_{i,1}\cdots t^{\varepsilon_{i,\ell_i}}w_{i,\ell_i}$ with $w_{i,r}\in F_d$ and $\varepsilon_{i,r}\in\{\pm 1\}$. Setting $p_{i,r}=w_{i,0}w_{i,1}\cdots w_{i,r-1}\in F_d$ and using $w_{i,0}\cdots w_{i,\ell_i}=e(c_i)=1$ in $F_d$ yields the exact free-group factorization
\[
c_i = \prod_{r=1}^{\ell_i}\bigl(p_{i,r}\,t^{\varepsilon_{i,r}}\,p_{i,r}^{-1}\bigr).
\]
Let $\ell=\sum_{i=1}^d\ell_i$. If $\ell\ge 1$, introduce $\ell$ leaf generators $x_1,\dots,x_\ell$, one for each factor $p_\alpha t^{\varepsilon_\alpha} p_\alpha^{-1}$, with defining conjugacy relation $t p_\alpha^{-1} x_\alpha^{-1} p_\alpha=1$ ($x_\alpha=p_\alpha t p_\alpha^{-1}$), and set $k=\ell$ and root $x_0=t$. Modulo these $\ell$ relations, each $c_i$ equals a word $\tilde{c}_i(x_1,\dots,x_k)=\prod_{r=1}^{\ell_i}x_{\alpha(i,r)}^{\varepsilon_{i,r}}\in F(x_1,\dots,x_k)$ containing neither $t$ nor $z_1,\dots,z_d$. Eliminating $z_i=\tilde{c}_i(x_1,\dots,x_k)$ ($1\le i\le d$) by reversible Tietze substitutions replaces each $p_\alpha^{-1}\in F_d$ by $u_\alpha=p_\alpha(\tilde{c}_1,\dots,\tilde{c}_d)^{-1}\in F(x_1,\dots,x_k)\subseteq F(x_0,\dots,x_k)$. (If $\ell=0$, so $c_i=1$ for all $i$, eliminating $z_i=1$ leaves $\langle x_0\mid\emptyset\rangle$; adjoining one leaf $x_1$ with $u_1=1$ and $x_0 x_1^{-1}=1$ gives $k=1$.) In both cases, we obtain a $k$-leaf word-labelled star $S_0=F/\nn{r_1,\dots,r_k}_F$ ($k\ge 1$, $r_\alpha=x_0 u_\alpha x_\alpha^{-1} u_\alpha^{-1}$) isomorphic to $S_{\mathrm{aux}}$ over $G$. Because $S_{\mathrm{aux}}\twoheadrightarrow G$ is surjective with perfect kernel $K_{\mathrm{aux}}$, the induced marking $\pi\colon F\twoheadrightarrow G$ is surjective and $\ker(S_0\twoheadrightarrow G)\cong K_{\mathrm{aux}}$ is perfect, whence $P/\sum_{\alpha=1}^k A[r_\alpha]=0$ by Lemma~\ref{lem:lyndon-seq}\eqref{itm:lyn-acyclic}. Thus $[r_1],\dots,[r_k]$ generate $P$, and all data $(k,\pi,u_1,\dots,u_k)$ were fixed prior to any choice of $m$, $\mathcal{T}$, or $\mathcal{P}$.
\end{proof}

\subsection{Equivalence of perfectness and an integral relation basis}\label{subsec:perfect-basis}

\begin{proposition}\label{prop:perfect-basis}
Let $G$ be a residually finite group admitting a surjective homomorphism $\pi_0\colon F_d\twoheadrightarrow G$ from a free group of finite rank $d\ge 1$ whose relation module $P_0=\ker\pi_0/[\ker\pi_0,\ker\pi_0]$ is free of rank $d-1$ as a left $A$-module ($A=\Z G$). Then for every integer $k\ge 0$, every surjective marking $\pi\colon F\twoheadrightarrow G$ on a free group $F$ of rank $k+1$ with $E=\ker\pi$ and $P=E/[E,E]$, and every $k$ elements $r_1,\dots,r_k\in E$, the kernel $K=\ker(F/\nn{r_1,\dots,r_k}_F\twoheadrightarrow G)$ is perfect if and only if $[r_1],\dots,[r_k]$ form a free left $A$-basis of $P$. In that case the $G$-cover $\widetilde{X}_G$ of the presentation two-complex is acyclic and $H_1(K;\Z)=H_2(K;\Z)=0$.
\end{proposition}

\begin{proof}
If $[r_1],\dots,[r_k]$ form a free left $A$-basis of $P$, then $K$ is perfect, $\widetilde{X}_G$ is acyclic, and $H_1(K;\Z)=H_2(K;\Z)=0$ by Lemma~\ref{lem:lyndon-seq}\eqref{itm:lyn-acyclic} (at $k=0$ the same proof applies with $\partial_2\colon 0\to A$).

Conversely, assume $K$ is perfect, so the left $A$-linear row map $\Phi_r\colon A^k\to P$, $(a_1,\dots,a_k)\mapsto\sum_{i=1}^k a_i[r_i]$, is surjective. Comparing the relation sequences~\eqref{eq:lyndon-exact} for $\pi$ and $\pi_0$ via the same split pullback as in Section~\ref{subsec:proof-def1} gives a left $A$-module isomorphism $\Theta\colon P\oplus A^d\xrightarrow{\sim} P_0\oplus A^{k+1}\cong A^{d-1}\oplus A^{k+1}=A^n$, where $n=k+d\ge 1$. The composite
\[
\Psi = \Theta\circ(\Phi_r\oplus\mathrm{id}_{A^d})\colon A^n = A^k\oplus A^d \twoheadrightarrow P\oplus A^d \xrightarrow{\;\sim\;} A^n
\]
is a surjective left $A$-linear endomorphism of the free module $A^n$, with $\ker\Psi=\ker\Phi_r\oplus\{0\}$. Because $A^n$ is free, $\Psi$ admits a left $A$-linear right inverse $\Sigma\colon A^n\to A^n$ with $\Psi\circ\Sigma=\mathrm{id}_{A^n}$. Writing elements of $A^n$ as row vectors so that left $A$-linear endomorphisms act by right multiplication by matrices in $M_n(A)$, let $B,C\in M_n(A)$ represent $\Psi$ and $\Sigma$; then $\Psi\circ\Sigma=\mathrm{id}_{A^n}$ reads $CB=I_n$.

We claim $BC=I_n$ in $M_n(A)$ (compare the characteristic-zero result of Kaplansky discussed in Montgomery~\cite[p.~539]{Montgomery1969}). Suppose $D=BC-I_n\ne 0$, and fix a nonzero entry $D_{i_0 j_0}=\sum_{g\in S_0}c_g g$ with finite nonempty support $S_0\subset G$ ($c_g\in\Z\setminus\{0\}$) and an element $g_0\in S_0$. Because $G$ is residually finite, for each $g\in S_0\setminus\{g_0\}$ there is a finite-index normal subgroup $N_g\trianglelefteq G$ with $g g_0^{-1}\notin N_g$. Put $N=\bigcap_{g\in S_0\setminus\{g_0\}}N_g$ ($N=G$ if $|S_0|=1$), a finite-index normal subgroup of $G$ with finite quotient $H=G/N$ and projection $q_H\colon G\twoheadrightarrow H$. Under the induced ring map $\bar{q}_H\colon\Z G\to\Q H$, $q_H(g_0)$ differs from $q_H(g)$ for every $g\in S_0\setminus\{g_0\}$, so the coefficient of $q_H(g_0)$ in $\bar{q}_H(D_{i_0 j_0})$ is $c_{g_0}\ne 0$, giving $\bar{q}_H(D)\ne 0$ in $M_n(\Q H)$. Yet $\bar{q}_H(C)\bar{q}_H(B)=I_n$ in the finite-dimensional $\Q$-algebra $M_n(\Q H)$ ($\dim_{\Q}M_n(\Q H)=n^2|H|<\infty$), so right multiplication by $\bar{q}_H(B)$ on $M_n(\Q H)$ is surjective, hence bijective, forcing $\bar{q}_H(B)\bar{q}_H(C)=I_n$ and $\bar{q}_H(D)=0$, a contradiction. Thus $BC=I_n$, so $\Sigma\circ\Psi=\mathrm{id}_{A^n}$, $\ker\Phi_r=\{0\}$, and $[r_1],\dots,[r_k]$ freely generate $P$.
\end{proof}

\begin{remark}[Non-invertibility of the root-deleted Jacobian]\label{rem:deleted-col}
Proposition~\ref{prop:perfect-basis} characterizes bases of the cycle module $P\subseteq A^{k+1}$, not invertibility of the $k\times k$ leaf submatrix $J_{\mathrm{leaf}}=\bigl(\bar{\pi}(\partial_j r_i)\bigr)_{1\le i,j\le k}$ obtained by deleting the root column $j=0$. Indeed, every row $(a_0,\dots,a_k)\in P=\ker\partial_1$ satisfies $\sum_{j=1}^k a_j(\pi(x_j)-1)=-a_0(\mu-1)\in A(\mu-1)$, whereas surjectivity of $\pi$ implies that $\theta\colon A^k\to I_G/A(\mu-1)$, $(b_1,\dots,b_k)\mapsto\sum_{j=1}^k b_j(\pi(x_j)-1)+A(\mu-1)$, is surjective. Since $\im(J_{\mathrm{leaf}})\subseteq\ker\theta$, $\coker(J_{\mathrm{leaf}})$ surjects onto $I_G/A(\mu-1)$, which identifies via left coset projection $\Z G\twoheadrightarrow\Z[G/\langle\mu\rangle]$ with the augmentation kernel $\ker(\Z[G/\langle\mu\rangle]\to\Z)$. Whenever $G\ne\langle\mu\rangle$ (so $|G/\langle\mu\rangle|\ge 2$, as for~\eqref{eq:marked-group}), $I_G/A(\mu-1)\ne 0$ and $J_{\mathrm{leaf}}$ is never invertible over $A$, even when $[r_1],\dots,[r_k]$ form a free $A$-basis of $P$.
\end{remark}

\section{The nine-vertex integral relation basis}\label{sec:nine-vertex}

\subsection{Semidirect normal form, residual finiteness, and four-mark generation}\label{subsec:group-nf}
Consider $G=\langle a,b\mid R=\mathtt{BBBAAbaBABa}\rangle$ and $q_0=\mathtt{AAbaBBABBa}\in G$ from~\eqref{eq:marked-group}. For each $j\in\Z$, set $u_j=b^j(ab^4)b^{-j}$, so $a=u_0 b^{-4}$, $a^{-1}=b^4 u_0^{-1}$, and $b u_j b^{-1}=u_{j+1}$. Collecting powers of $b$ to the right rewrites $R=b^{-3}(b^4 u_0^{-1})(b^4 u_0^{-1})b(u_0 b^{-4})b^{-1}(b^4 u_0^{-1})b^{-1}(u_0 b^{-4})$ as $u_1^{-1} u_5^{-1} u_6 u_5^{-1} u_4$, whose $b^j$-conjugates yield the invertible two-sided shift recurrence
\begin{equation}\label{eq:shift-rec}
u_{j+5} = u_{j+4} u_j u_{j+3}^{-1} u_{j+4}, \qquad u_j = u_{j+4}^{-1} u_{j+5} u_{j+4}^{-1} u_{j+3} \qquad (j\in\Z).
\end{equation}

\begin{lemma}\label{lem:G-res-fin}
The group $G$ of~\eqref{eq:marked-group} satisfies:
\begin{enumerate}
\item\label{itm:G-semi} $G\cong F(u_0,u_1,u_2,u_3,u_4)\rtimes_\varphi\langle b\rangle\cong F_5\rtimes\Z$, where the automorphism $\varphi$ sends $(u_0,\dots,u_4)$ to $(u_1,u_2,u_3,u_4,u_4 u_0 u_3^{-1} u_4)$; in particular, any five consecutive $u_j$ freely generate the fibre $F_5$, and normal form $(w,h)\in F_5\times\Z$ ($g=w b^h$) decides word equality in $G$ exactly;
\item\label{itm:G-rf} $G$ is residually finite, and the relation module $P_0$ of its defining two-generator presentation $\pi_0\colon F(a,b)\twoheadrightarrow G$ is a free left $A$-module of rank one generated by $[R]$, so Proposition~\ref{prop:perfect-basis} applies to $G$ with $d=2$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~\eqref{itm:G-semi}, $\varphi$ has two-sided inverse $\varphi^{-1}(u_0,\dots,u_4)=(u_3^{-1}u_4 u_3^{-1}u_2,\allowbreak u_0,\allowbreak u_1,\allowbreak u_2,\allowbreak u_3)$ by~\eqref{eq:shift-rec}. Mapping $G\to F_5\rtimes_\varphi\langle b\rangle$ by $a\mapsto u_0 b^{-4}$ and $b\mapsto b$ sends $R$ to $u_1^{-1}u_5^{-1}\varphi(u_5)u_5^{-1}u_4=1$ since $\varphi(u_4)=u_4 u_0 u_3^{-1}u_4=u_5$ and $\varphi(u_5)=u_5 u_1 u_4^{-1}u_5$, and the reverse map $u_j\mapsto b^j(ab^4)b^{-j}$ ($0\le j\le 4$), $b\mapsto b$ is mutually inverse on generators. (Changing the fibre basis to $(z_0,\dots,z_4)=(u_0,\allowbreak u_3^{-1}u_2,\allowbreak u_1,\allowbreak u_4^{-1}u_3,\allowbreak u_2)=(\mathtt{abbbb},\allowbreak\mathtt{BABabb},\allowbreak\mathtt{babbb},\allowbreak\mathtt{ABab},\allowbreak\mathtt{bbabb})$ conjugates $\varphi$ to the low-growth map $P(z_0,\dots,z_4)=(z_2,\allowbreak z_3,\allowbreak z_4,\allowbreak z_3 z_0^{-1},\allowbreak z_4 z_1^{-1})$ with inverse $(z_3^{-1}z_1,\allowbreak z_4^{-1}z_2,\allowbreak z_0,\allowbreak z_1,\allowbreak z_2)$. In that dictionary, the height-one mark $z_0^{-1}z_1^{-1}b=\mathtt{BBBBABBAbabb}$ is conjugate to $q_0$ via $(\mathtt{AAbabb})\allowbreak(\mathtt{BBBBABBAbabb})\allowbreak(\mathtt{AAbabb})^{-1}\allowbreak=q_0$ by free reduction.)

For~\eqref{itm:G-rf}, let $g=w b^h\in G\setminus\{1\}$ ($w\in F_5$ reduced, $h\in\Z$). If $h\ne 0$, the height homomorphism $\htb\colon G\twoheadrightarrow\Z\twoheadrightarrow\Z/(|h|+1)\Z$ ($a\mapsto -4$, $b\mapsto 1$) separates $g$ from $1$. If $h=0$, write the nonempty reduced word $w=\ell_1\cdots\ell_r$ ($r\ge 1$, $\ell_t\in\{u_0^{\pm 1},\dots,u_4^{\pm 1}\}$). On $\{0,1,\dots,r\}$, for each $0\le s\le 4$ the partial map sending $t-1\mapsto t$ when $\ell_t=u_s$ and $t\mapsto t-1$ when $\ell_t=u_s^{-1}$ is well-defined and injective because $w$ has no adjacent inverse letters (the path case of Stallings~\cite[Theorem~6.1]{Stallings1983}). Extending each partial injection to a permutation in $S_{r+1}$ defines a homomorphism $\tau\colon F_5\to S_{r+1}$ (acting on the right, so $\ell_1$ acts first) moving $0$ to $r\ne 0$, whence $w\notin\ker\tau$ and $[F_5:\ker\tau]\le(r+1)!=N_0$. Because $F_5$ is finitely generated, it has only finitely many subgroups of index at most $N_0$, since each arises as a point stabilizer in an action on at most $N_0$ letters. Their intersection $C$ is a characteristic finite-index subgroup of $F_5$ missing $w$. Then $\varphi(C)=C$ and $\varphi$ induces an automorphism of finite order $e\ge 1$ on $F_5/C$, so $C\rtimes\langle b^e\rangle\trianglelefteq G$ has finite index $|F_5/C|\cdot e$ and misses $w$.

Finally, $P_0$ is generated over $A$ by $[R]$, so we need only prove $\alpha\cdot\bar{\Phi}_0([R])\ne 0$ for every $\alpha\in A\setminus\{0\}$. Computing $\bar{\pi}_0(\partial_a R)\in A$ from $R=\mathtt{BBBAAbaBABa}$ along prefixes in $G$ gives five signed group elements:
\[
\begin{aligned}
\bar{\pi}_0(\partial_a R) &= -b^{-3}a^{-1} - b^{-3}a^{-2} + b^{-3}a^{-2}b\\
&\quad - b^{-3}a^{-2}bab^{-1}a^{-1} + b^{-3}a^{-2}bab^{-1}a^{-1}b^{-1},
\end{aligned}
\]
whose $\htb$-values in $\Z$ are $1$, $5$, $6$, $5$, and $4$, respectively, with a \emph{unique} term $g_{\max}=b^{-3}a^{-2}b$ of maximum height $6$ (the two height-$5$ terms $-u_1^{-1}u_5^{-1}b^5$ and $-u_4^{-1}b^5$ are also distinct since $u_4\ne u_5 u_1$). If $\alpha=\sum_{g\in S_\alpha}c_g g\ne 0$ has maximum height $h_{\max}=\max\{\htb(g) : g\in S_\alpha\}$, then in $\alpha\,\bar{\pi}_0(\partial_a R)$ the terms of height $h_{\max}+6$ are strictly $\sum_{\htb(g)=h_{\max}}c_g(g g_{\max})$, which cannot cancel because right multiplication by $g_{\max}$ in $G$ is injective. Hence $[R]$ is $A$-torsion-free and $P_0\cong A^1$.
\end{proof}

\begin{lemma}[Generation by four marks]\label{lem:four-marks}
In $G$, put $m_0=\mathtt{AbaBBABB}$ and the four conjugate marks $p=am_0 a^{-1}$, $q=a^{-1}m_0 a=q_0$, $r=bm_0 b^{-1}$, and $m=m_0$. Then $\mathtt{pQRQR}=ba$ and $\mathtt{PMPMQRprqP}=a$ in $G$, so $\{p,q,r,m\}$ generates $G$ and Theorem~\ref{thm:deficiency-one} applies on four vertices.
\end{lemma}

\begin{proof}
Direct evaluation in the normal form of Lemma~\ref{lem:G-res-fin}\eqref{itm:G-semi} gives
\[
\begin{gathered}
a^{-1}m_0 a = q_0, \qquad \mathtt{pQRQR} = (u_1,-3) = \mathrm{nf}(ba),\\
\mathtt{PMPMQRprqP} = (u_0,-4) = \mathrm{nf}(a),
\end{gathered}
\]
whence $b=(ba)a^{-1}\in\langle p,q,r,m\rangle$ and $\langle p,q,r,m\rangle=G$.
\end{proof}

\subsection{Free reference coordinates on nine vertices}\label{subsec:free-coords}
Let $F=F(\mathtt{q},\allowbreak\mathtt{p},\allowbreak\mathtt{s},\allowbreak\mathtt{r},\allowbreak\mathtt{w},\allowbreak\mathtt{f},\allowbreak\mathtt{g},\allowbreak\mathtt{h},\allowbreak\mathtt{i})$. Within $F$ (lifting $a,b$ to free words on the vertices, temporarily denoted $\tilde{a},\tilde{b}$ to distinguish them from elements of $G$), define
\begin{equation}\label{eq:free-change}
\begin{aligned}
\tilde{c}_0 &= \mathtt{p}(\mathtt{rq})^{-2}, & \tilde{c}_1 &= \mathtt{s}(\mathtt{wq})^{-2}, & \tilde{a} &= \mathtt{q}^{-1}\tilde{c}_1, & \tilde{b} &= \tilde{c}_0\tilde{a}^{-1},\\
h_0 &= \mathtt{q}\tilde{c}_0^{-1}\mathtt{r}^{-1}\tilde{c}_0, & h_1 &= \mathtt{q}\tilde{c}_1^{-1}\mathtt{w}^{-1}\tilde{c}_1, & h_j &= \mathtt{q}v_j^{-1} &&(2\le j\le 5),
\end{aligned}
\end{equation}
where $(v_2,v_3,v_4,v_5)=(\mathtt{f},\mathtt{g},\mathtt{h},\mathtt{i})$.

\begin{lemma}\label{lem:free-coords}
The nine elements $(\tilde{a},\tilde{b},\mathtt{q},h_0,h_1,h_2,h_3,h_4,h_5)$ form a free basis of $F$. Under the marking $\pi\colon F\twoheadrightarrow G$ of~\eqref{eq:nine-marks}, $\pi(\tilde{a})=a$, $\pi(\tilde{b})=b$, $\pi(\mathtt{q})=q_0$, and $\pi(h_j)=1$ ($0\le j\le 5$), and the eight reference relators
\begin{equation}\label{eq:ref-rows}
(S_0,\dots,S_7) = \bigl(R(\tilde{a},\tilde{b}),\;\mathtt{q}\,q_0(\tilde{a},\tilde{b})^{-1},\;h_0,\;h_1,\;h_2,\;h_3,\;h_4,\;h_5\bigr)
\end{equation}
normally generate $E=\ker\pi$ and have classes $[S_0],\dots,[S_7]$ forming a free left $A$-basis of $P=E/[E,E]$.
\end{lemma}

\begin{proof}
Inversion of~\eqref{eq:free-change} is immediate in $F$: from $(\tilde{a},\tilde{b},\mathtt{q},h_0,\dots,h_5)$ one recovers $\tilde{c}_0=\tilde{b}\tilde{a}$, $\tilde{c}_1=\mathtt{q}\tilde{a}$, then $\mathtt{r}=\tilde{c}_0 h_0^{-1}\mathtt{q}\tilde{c}_0^{-1}$ and $\mathtt{w}=\tilde{c}_1 h_1^{-1}\mathtt{q}\tilde{c}_1^{-1}$, then $\mathtt{p}=\tilde{c}_0(\mathtt{rq})^2$ and $\mathtt{s}=\tilde{c}_1(\mathtt{wq})^2$, and finally $(\mathtt{f},\mathtt{g},\mathtt{h},\mathtt{i})=(h_2^{-1}\mathtt{q},h_3^{-1}\mathtt{q},h_4^{-1}\mathtt{q},h_5^{-1}\mathtt{q})$. Both compositions reduce freely to the identity on all nine letters, so $(\tilde{a},\tilde{b},\mathtt{q},h_0,\dots,h_5)$ is a free basis of $F$. Because this basis transformation sends $\pi$ to the map $\tilde{a}\mapsto a$, $\tilde{b}\mapsto b$, $\mathtt{q}\mapsto q_0$, $h_j\mapsto 1$, killing $S_1,\dots,S_7$ eliminates $\mathtt{q}=q_0(\tilde{a},\tilde{b})$ and $h_j=1$ and reduces $F/\nn{S_0,\dots,S_7}_F$ to $\langle\tilde{a},\tilde{b}\mid R(\tilde{a},\tilde{b})\rangle\cong G$, proving $\nn{S_0,\dots,S_7}_F=E$ (so $K_{\mathrm{ref}}=\{1\}$ is trivially perfect). By Proposition~\ref{prop:perfect-basis} and Lemma~\ref{lem:G-res-fin}\eqref{itm:G-rf} (or directly by evaluating left Fox derivatives in the basis $(\tilde{a},\tilde{b},\mathtt{q},h_0,\dots,h_5)$: derivatives with respect to $h_0,\dots,h_5$ and then $\mathtt{q}$ form a lower-triangular unit system forcing all coefficients except that of $S_0$ to vanish, and Lemma~\ref{lem:G-res-fin}\eqref{itm:G-rf} eliminates the coefficient of $S_0$), $[S_0],\dots,[S_7]$ freely generate $P$ over $A$.
\end{proof}

\subsection{Conceptual right-module completion: proof of Theorem~\ref{thm:nine-star}\eqref{itm:nine-conceptual}}\label{subsec:conceptual}
In $G$, write $q=q_0$, $(c_0,c_1)=(ba,qa)$, $(a_0,a_1)=(a,c_0 q^{-1})$, $\rho_i=c_i q c_i^{-1}$, $p_i=c_i(\rho_i q)^2$, $m_i=a_i q a_i^{-1}$, and $(U_0,U_1)=(a^{-2},(c_0 q^{-1} c_0)^{-1})$. Table~\ref{tab:quadruples} lists their normal forms $(w,h)$ in the shift basis $(u_0,\dots,u_4)$ (where in Table~\ref{tab:quadruples} alone $\mathtt{a},\mathtt{b},\mathtt{c},\mathtt{d},\mathtt{e}$ denote $u_0,\dots,u_4$).

\begin{table}[htbp]
\centering
\caption{Normal forms $(w,h)$ in $F(u_0,\dots,u_4)\rtimes\langle b\rangle$ ($\mathtt{a}\dots\mathtt{e}=u_0\dots u_4$; root $q_0=(\mathtt{dEdAB},1)$).}\label{tab:quadruples}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Element in $G$ & $i=0$ & $i=1$ \\
\midrule
$a_i$ & $(\mathtt{a},\,-4)$ & $(\mathtt{dEd},\,-4)$ \\
$c_i$ & $(\mathtt{b},\,-3)$ & $(\mathtt{dEdA},\,-3)$ \\
$m_i = a_i q_0 a_i^{-1}$ & $(\mathtt{aDeD},\,1)$ & $(\mathtt{baD},\,1)$ \\
$\rho_i = c_i q_0 c_i^{-1}$ & $(\mathtt{baD},\,1)$ & $(\mathtt{dEcbaD},\,1)$ \\
$p_i = c_i(\rho_i q_0)^2 = a_i^2 q_0 a_i^{-2}$ & $(\mathtt{bCdEdB},\,1)$ & $(\mathtt{dEdBcD},\,1)$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:nine-star}\eqref{itm:nine-conceptual}]
From Table~\ref{tab:quadruples} and~\eqref{eq:shift-rec}, normal-form arithmetic verifies $p_i=a_i^2 q a_i^{-2}$ and $U_i p_i U_i^{-1}=q$ for $i\in\{0,1\}$ (for $i=1$, $a_1=c_0 q^{-1}$ and $U_1=(a_1 c_0)^{-1}$ give $a_1^{-1} p_1 a_1=a_1 q a_1^{-1}=c_0 q c_0^{-1}$, so conjugating by $c_0^{-1}$ yields $q$). Moreover, in each quadruple $(p_i,q,\rho_i,m_i)$ ($i=0,1$), substituting into $\mathtt{pQRQR}$ and $\mathtt{PMPMQRprqP}$ recovers $c_i$ and $a_i$, respectively: for $i=0$, $b=c_0 a_0^{-1}$ gives $\langle a,b\rangle=G$, and for $i=1$, $a=q^{-1}c_1$ and $b=(a_1 q)a^{-1}=c_0 a^{-1}$ likewise give $\langle a,b\rangle=G$. Thus each quadruple $(p_i,q,\rho_i,m_i)$ generates $G$.

Choose the eight initial word labels in leaf order $(\mathtt{p},\mathtt{s},\mathtt{r},\mathtt{w},\mathtt{f},\mathtt{g},\mathtt{h},\mathtt{i})$ to be
\begin{equation}\label{eq:init-labels}
(u_1,\dots,u_8) = \bigl(\tilde{a}^{-2},\;(\tilde{c}_0\mathtt{q}^{-1}\tilde{c}_0)^{-1},\;\tilde{c}_0^{-1},\;\tilde{c}_1^{-1},\;1,\;1,\;1,\;1\bigr) \in F^8.
\end{equation}
Their images $(U_0,U_1,c_0^{-1},c_1^{-1},1,1,1,1)$ in $G$ satisfy $q\pi(u_\alpha)\pi(x_\alpha)^{-1}\pi(u_\alpha)^{-1}=1$, so all eight initial relators $r_\alpha=\mathtt{q}u_\alpha x_\alpha^{-1} u_\alpha^{-1}$ belong to $E$. Moreover, for $\alpha=3,4$ (leaves $\mathtt{r},\mathtt{w}$), substituting $\mathtt{r}=\tilde{c}_0 h_0^{-1}\mathtt{q}\tilde{c}_0^{-1}$ and $\mathtt{w}=\tilde{c}_1 h_1^{-1}\mathtt{q}\tilde{c}_1^{-1}$ gives $r_3=\mathtt{q}\tilde{c}_0^{-1}\mathtt{r}^{-1}\tilde{c}_0=h_0=S_2$ and $r_4=h_1=S_3$ identically in $F$, while $r_5,\dots,r_8$ equal $h_2,\dots,h_5=S_4,\dots,S_7$ identically in $F$. Expressing $[r_1],\dots,[r_8]$ in the free left $A$-basis $[S_0],\dots,[S_7]$ of Lemma~\ref{lem:free-coords} as $[r_{\alpha+1}]=\sum_{\beta=0}^7 M_{\alpha\beta}[S_\beta]$ ($0\le\alpha\le 7$) therefore produces an $8\times 8$ matrix over $A$ of block form
\begin{equation}\label{eq:initial-M}
\begin{gathered}
M = \begin{pmatrix}
M_0 & \operatorname{diag}(\alpha_0,\alpha_1) & 0\\
0 & I_2 & 0\\
0 & 0 & I_4
\end{pmatrix},\\
\alpha_i = U_i c_i(1 + \rho_i q)c_i \in A \quad (i=0,1), \qquad \varepsilon(M_0) = \begin{pmatrix}-2&-3\\-3&-4\end{pmatrix}.
\end{gathered}
\end{equation}
Let us verify both formulas in~\eqref{eq:initial-M}. In the free basis $(\tilde{a},\tilde{b},\mathtt{q},h_0,\dots,h_5)$, $S_0$ and $S_1$ do not involve $h_0,\dots,h_5$, while $\bar{\pi}(\partial_{h_j} S_{2+\ell})=\delta_{j\ell}$. Hence for $i\in\{0,1\}$, $M_{i,2+j}=\bar{\pi}(\partial_{h_j} r_{i+1})$. Since $u_1=\tilde{a}^{-2}$ and $u_2=(\tilde{c}_0\mathtt{q}^{-1}\tilde{c}_0)^{-1}$ lie in $F(\tilde{a},\tilde{b},\mathtt{q})$ (as $\tilde{c}_0=\tilde{b}\tilde{a}$ and $\tilde{c}_1=\mathtt{q}\tilde{a}$ depend only on $\tilde{a},\tilde{b},\mathtt{q}$), their $h_j$-derivatives vanish. By~\eqref{eq:fox-left}, $0=\partial_{h_j}(x_{i+1}x_{i+1}^{-1})=\partial_{h_j}(x_{i+1})+x_{i+1}\partial_{h_j}(x_{i+1}^{-1})$, so $\partial_{h_j}(x_{i+1}^{-1})=-x_{i+1}^{-1}\partial_{h_j}(x_{i+1})$, and thus
\[
\bar{\pi}(\partial_{h_j} r_{i+1}) = -\pi(\mathtt{q}u_{i+1}x_{i+1}^{-1})\,\bar{\pi}(\partial_{h_j} x_{i+1}) = -U_i\,\bar{\pi}(\partial_{h_j} x_{i+1}),
\]
since $\pi(\mathtt{q}u_{i+1}x_{i+1}^{-1})=\pi(u_{i+1})=U_i$. Here $x_1=\mathtt{p}=\tilde{c}_0(\tilde{c}_0 h_0^{-1}\mathtt{q}\tilde{c}_0^{-1}\mathtt{q})^2$ and $x_2=\mathtt{s}=\tilde{c}_1(\tilde{c}_1 h_1^{-1}\mathtt{q}\tilde{c}_1^{-1}\mathtt{q})^2$, so $\partial_{h_j} x_{i+1}=0$ for $j\ne i$, while for $j=i$ we have $\pi(\tilde{c}_i h_i^{-1}\mathtt{q}\tilde{c}_i^{-1})=\rho_i$ and $\bar{\pi}(\partial_{h_i}(h_i^{-1}))=-1$, whence
\[
\bar{\pi}(\partial_{h_i} x_{i+1}) = -c_i^2 - c_i(\rho_i q)c_i = -c_i(1 + \rho_i q)c_i
\]
and $M_{i,2+i}=U_i c_i(1+\rho_i q)c_i=\alpha_i$. For $\varepsilon(M_0)$, pass to $F^{\mathrm{ab}}$ on $(\tilde{a},\tilde{b},\mathtt{q})$ after setting $h_j=1$: in additive notation, $r_{i+1}$ has exponent vector $[q]-[x_{i+1}]=-[c_i]-3[q]$, so $[r_1]=(-1,-1,-3)=-2(-1,-4,0)-3(1,3,1)$ and $[r_2]=(-1,0,-4)=-3(-1,-4,0)-4(1,3,1)$ in the basis $[S_0]=(-1,-4,0)$ and $[S_1]=(1,3,1)$ of $R$ and $\mathtt{q}\,q_0^{-1}$. Hence $B=\varepsilon(M_0)=\bigl(\begin{smallmatrix}-2&-3\\-3&-4\end{smallmatrix}\bigr)$, with $\det B=-1$.

Now consider the quotient \emph{right} $A$-module $C=A/(q-1)A$ (no ring structure on $C$ is used; right multiplication by elements of $A$ preserves the right ideal $(q-1)A$). Project the columns of $M$ entrywise to $C^8$, denoting the projections of the coordinate vectors of $A^8$ by $e_0,e_1,f_0,\dots,f_5$ (top two coordinates $e_0,e_1$ and lower six $f_0,\dots,f_5$). All scalar multiplications on columns act on the \emph{right}.

\emph{Stage 1 (four right column additions into columns $4,5,6,7$):}
Differentiate the initial rows in the original vertex basis $(\mathtt{q},\mathtt{p},\mathtt{s},\dots,\mathtt{i})$ with respect to $x_{i+1}\in\{\mathtt{p},\mathtt{s}\}$ ($i=0,1$). For any row $r=\mathtt{q}ux^{-1}u^{-1}\in E$, we have $\pi(\mathtt{q}ux^{-1})=\pi(u)$ and $\partial_{x_{i+1}}(u^{-1})=-u^{-1}(\partial_{x_{i+1}} u)$, so the product rule~\eqref{eq:fox-left} gives
\[
\begin{aligned}
\bar{\pi}(\partial_{x_{i+1}} r) &= q\,\bar{\pi}(\partial_{x_{i+1}} u) - \pi(u)\,\delta_{x,x_{i+1}} - \pi(u)\pi(u)^{-1}\bar{\pi}(\partial_{x_{i+1}} u)\\
&= (q - 1)\,\bar{\pi}(\partial_{x_{i+1}} u) - \pi(u)\,\delta_{x,x_{i+1}}.
\end{aligned}
\]
Projecting to $C=A/(q-1)A$ kills $(q-1)\bar{\pi}(\partial_{x_{i+1}}u)$, so the column $\bigl(\bar{\pi}(\partial_{x_{i+1}} r_\alpha)\bigr)_{\alpha=1}^8$ projects in $C^8$ to $-e_i U_i$. On the other hand, by left $A$-linearity in Lemma~\ref{lem:lyndon-seq} (compare the change-of-generators rule~\cite[p.~552, (2.6)]{Fox1953}), $\bar{\pi}(\partial_{x_{i+1}} r_\alpha)=\sum_{\beta=0}^7 M_{\alpha\beta}\,\bar{\pi}(\partial_{x_{i+1}} S_\beta)$, and $\partial_{x_{i+1}} S_\beta=0$ for $\beta\ge 4$ because $h_2,\dots,h_5$ involve only $\mathtt{q},\mathtt{f},\mathtt{g},\mathtt{h},\mathtt{i}$. Thus $-e_i U_i\in C^8$ is a right $A$-linear combination of the first four projected columns of $M$ alone. With $j=2+2i$ ($j=2$ for $i=0$ and $j=4$ for $i=1$), four elementary right column additions change the last four projected columns $f_2,f_3,f_4,f_5$ to
\[
f_j' = f_j + e_i U_i, \qquad f_{j+1}' = f_{j+1} + e_i U_i c_i \qquad (i=0,1).
\]

\emph{Stage 2 (two right column additions into columns $2,3$):}
Notice that right multiplication on $f_j'$ and $f_{j+1}'$ by elements of $(q-1)A$ annihilates $f_j,f_{j+1}\in C^8$ (since $1\cdot(q-1)\in(q-1)A$), while on the top coordinates it supplies $e_i U_i(q-1)A$ and $e_i U_i c_i(q-1)A=e_i U_i(\rho_i-1)c_i A=e_i U_i(\rho_i-1)A$ (using $c_i q=\rho_i c_i$ and invertibility of $c_i$ in $A$). Furthermore, $U_i(p_i-1)=(U_i p_i U_i^{-1}-1)U_i=(q-1)U_i\in(q-1)A$, so $e_i U_i(p_i-1)A=0$ in $C^8$. Since $vw-1=(v-1)w+(w-1)$ and $v^{-1}-1=-(v-1)v^{-1}$, the right $A$-span of $f_j',f_{j+1}'$ in $C^8$ contains $e_i U_i(v-1)A$ for every $v\in H_i=\langle p_i,q,\rho_i\rangle\le G$, with zero lower six coordinates.

Next consider the intermediate free basis $(\mathtt{q},\tilde{c}_0,\tilde{c}_1,h_0,\dots,h_5)$ of $F$ (obtained from Lemma~\ref{lem:free-coords} via $\tilde{c}_1=\mathtt{q}\tilde{a}$, $\tilde{c}_0=\tilde{b}\tilde{a}$). In these coordinates $h_0,\dots,h_5$ are independent generators, so $\partial_{\tilde{c}_i} S_\beta=0$ for all $2\le\beta\le 7$; hence $\bigl(\bar{\pi}(\partial_{\tilde{c}_i} r_\alpha)\bigr)_{\alpha=1}^8$ is a right $A$-linear combination of the \emph{first two} columns of $M$ alone. For $\alpha\ge 3$, $x_\alpha$ is $h_{\alpha-3}^{-1}\mathtt{q}$ ($\alpha\ge 5$, zero derivative) or $\tilde{c}_{i'} h_{i'}^{-1}\mathtt{q}\tilde{c}_{i'}^{-1}$ ($\alpha=3,4$, where $\bar{\pi}(\partial_{\tilde{c}_i} x_\alpha)=1-\rho_i$ for $i'=i$, giving $-c_i^{-1}(1-\rho_i)=(q-1)c_i^{-1}\equiv 0$ in $C$), while for $\alpha=1,2$ ($x_{i'+1}=\tilde{c}_{i'}(y_{i'}\mathtt{q})^2$ with $y_{i'}=\tilde{c}_{i'} h_{i'}^{-1}\mathtt{q}\tilde{c}_{i'}^{-1}$) only $i'=i$ contributes after projection, since $(q-1)\bar{\pi}(\partial_{\tilde c_i}u_\alpha)$ projects to zero. Because $\varepsilon_F(\mathtt{q}y_i\mathtt{q})=\varepsilon_F(\mathtt{q})=1$ in the left Fox product rule~\eqref{eq:fox-left}, $\bar{\pi}(\partial_{\tilde{c}_i} x_{i+1})=1+c_i(1-\rho_i)+c_i(\rho_i q)(1-\rho_i)$, yielding
\[
-e_i U_i D_i \in C^8, \qquad D_i = 1 + c_i(1 + \rho_i q)(1 - \rho_i) \in \Z H_i,
\]
where $c_i=\mathtt{pQRQR}\in H_i=\langle p_i,q,\rho_i\rangle$. Since $1-D_i=-c_i(1+\rho_i q)(1-\rho_i)$ has augmentation $0$ in $\Z H_i$, $e_i U_i(1-D_i)$ already lies in the right $A$-span of $f_j',f_{j+1}'$ in $C^8$. Negate the derivative column and add the correction. This gives $e_i U_i D_i+e_i U_i(1-D_i)=e_i U_i$ as a right $A$-linear combination of columns $0,1$ and $4,5,6,7$, \emph{without} using columns $2$ or $3$. Use the right coefficient $a_i-c_i(1+\rho_i q)c_i$ on this combination. The resulting additions to columns $2$ and $3$ replace $f_0+e_0\alpha_0$ and $f_1+e_1\alpha_1$ by
\[
f_0' = f_0 + e_0 U_0 a_0, \qquad f_1' = f_1 + e_1 U_1 a_1.
\]

\emph{Stage 3 (two final right column additions into columns $0,1$):}
Right-multiplying $f_i'$ ($i=0,1$) by $(q-1)A$ annihilates $f_i$ in $C^8$ and supplies $e_i U_i a_i(q-1)A=e_i U_i(m_i-1)a_i A=e_i U_i(m_i-1)A$ with zero lower six coordinates. Together with $f_j',f_{j+1}'$ from Stage~2, the last six columns now generate $e_i U_i(v-1)A$ for all $v\in\langle p_i,q,\rho_i,m_i\rangle=G$, i.e., all of $e_i U_i I_G$ independently in each top coordinate $i\in\{0,1\}$, with zero lower six coordinates. In columns $0$ and $1$ of $M$, for $i\in\{0,1\}$ and $\beta\in\{0,1\}$, write $M_{i\beta}=U_i(U_i^{-1} M_{i\beta})$; because $\varepsilon(U_i^{-1} M_{i\beta})=\varepsilon(M_{i\beta})=B_{i\beta}$, the difference $U_i^{-1} M_{i\beta}-B_{i\beta}$ lies in $I_G$, so $M_{i\beta}-U_i B_{i\beta}\in U_i I_G$. Two right column additions from the last six columns into columns $0$ and $1$ therefore transform the projected top-left $2\times 2$ block into $\operatorname{diag}(U_0,U_1)B$.

Lifting all eight right column shears (each a product of elementary matrices) from $C$ to $A$ defines an invertible product $W\in E_8(A)\subseteq\GL_8(A)$, and the resulting projected matrix in $C^{8\times 8}$ lifts to the block upper-triangular matrix
\begin{equation}\label{eq:matrix-cert}
T = \begin{pmatrix}
\operatorname{diag}(U_0,U_1)\begin{pmatrix}-2&-3\\-3&-4\end{pmatrix} & *\\
0 & I_6
\end{pmatrix} \in \GL_8(A), \qquad TW^{-1} = M + (q_0 - 1)L,
\end{equation}
where $T\in\GL_8(A)$ because $\det B=-1$ makes $B\in\GL_2(\Z)$ and $\operatorname{diag}(U_0,U_1)\in\GL_2(A)$. Indeed, by construction every entry of $MW-T$ lies in the right ideal $(q_0-1)A$; right-multiplying by $W^{-1}\in M_8(A)$ preserves $(q_0-1)A$ entrywise, so every entry of $M-TW^{-1}$ has the form $-(q_0-1)L_{\alpha\beta}$ for some $L\in M_8(A)$. Lifting each row of $L$, namely $\sum_{\beta=0}^7 L_{\alpha\beta}[S_\beta]\in P$, to an element $d_{\alpha+1}\in E$ and setting $u_{\alpha+1}^{\mathrm{bas}}=d_{\alpha+1}u_{\alpha+1}$ shifts the row matrix by~\eqref{eq:label-shift} to $M+(q_0-1)L=TW^{-1}\in\GL_8(A)$. Hence the new rows form a free left $A$-basis of $P$, and Lemma~\ref{lem:lyndon-seq}\eqref{itm:lyn-acyclic} gives acyclicity of $\widetilde{X}_G$ and $H_1(K;\Z)=H_2(K;\Z)=0$.
\end{proof}

\begin{remark}[Sidedness in~\eqref{eq:matrix-cert}]\label{rem:sidedness}
Three module actions coexist in~\eqref{eq:matrix-cert}: $P$ is a \emph{left} $A$-module (rows of $M$ express $[r_{\alpha+1}]=\sum_\beta M_{\alpha\beta}[S_\beta]$), the eight column shears $W$ multiply $M$ on the \emph{right}, and $(q_0-1)$ multiplies $L$ on the \emph{left} because~\eqref{eq:label-shift} adds $(q_0-1)[h_{\alpha+1}]=\sum_\beta (q_0-1)L_{\alpha\beta}[S_\beta]$. Replacing $(q_0-1)L$ by $L(q_0-1)$ fails~\eqref{eq:matrix-cert} (Section~\ref{sec:checks}).
\end{remark}

\subsection{Certificate reconstruction, $A_5$ surjection, and infinite family}\label{subsec:a5-proof}

\begin{table}[htbp]
\centering
\caption{Reconstructed nine-vertex star labels, integral row supports of $TW^{-1}$, and $A_5$ conjugator images (left action on $\{0,1,2,3,4\}$, rightmost factor first).}\label{tab:nine-cert}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}llrrll@{}}
\toprule
Leaf & Mark in $G$ & Reduced length & Row support & Cycle form in $A_5$ & One-line image \\
\midrule
$\mathtt{p}$ & $c_0(\rho_0 q_0)^2$ & $298{,}932$ & $10{,}284$ & $a_* = (0\,1\,2)$ & $\mathtt{12034}$ \\
$\mathtt{s}$ & $c_1(\rho_1 q_0)^2$ & $679{,}819$ & $27{,}973$ & $\mathrm{id}$ & $\mathtt{01234}$ \\
$\mathtt{r}$ & $\rho_0$ & $130{,}829$ & $5{,}343$ & $\mathrm{id}$ & $\mathtt{01234}$ \\
$\mathtt{w}$ & $\rho_1$ & $289{,}837$ & $12{,}189$ & $a_*^{-1} = (0\,2\,1)$ & $\mathtt{20134}$ \\
$\mathtt{f}$ & $q_0$ & $230{,}392$ & $9{,}356$ & $(0\,3)(1\,4)$ & $\mathtt{34201}$ \\
$\mathtt{g}$ & $q_0$ & $230{,}976$ & $9{,}352$ & $a_* = (0\,1\,2)$ & $\mathtt{12034}$ \\
$\mathtt{h}$ & $q_0$ & $767{,}700$ & $31{,}735$ & $\mathrm{id}$ & $\mathtt{01234}$ \\
$\mathtt{i}$ & $q_0$ & $530{,}156$ & $22{,}076$ & $a_*^{-1} = (0\,2\,1)$ & $\mathtt{20134}$ \\
\midrule
\textbf{Total} & & $\mathbf{3{,}158{,}641}$ & $\mathbf{128{,}308}$ & & \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:nine-star}\eqref{itm:nine-a5}--\eqref{itm:nine-apply} and Corollary~\ref{cor:infinite-family}]
Put $N=E\cap F(\mathtt q,\mathtt f)$. The equal marks have infinite order by height, so $N$ is the kernel of the map from this two-generator free group to $\Z$ taking both letters to $1$. We first show that the desired alternating-group image can be achieved after \emph{any} basis completion in part~(1).

Let $a_*=(0\,1\,2)$ and $b_*=(2\,3\,4)$ act on the left, with the rightmost factor acting first. Send $\mathtt f$ to $b_*$ and the other letters to $a_*$, obtaining $\sigma_0\colon F\to A_5$. These two permutations generate $A_5$. Indeed, their subgroup contains $a_*b_*^{-1}=(0\,1\,2\,4\,3)$, so its order is divisible by $15$. At order $15$ the Sylow $3$-subgroup would be unique, whereas the two cycles generate different subgroups of order three. Order $30$ would give an index-two subgroup of the simple group $A_5$. Thus the order is $60$. The image of $N$ is normal in $\sigma_0(F(\mathtt q,\mathtt f))=A_5$ and contains $a_*b_*^{-1}$. Simplicity and perfectness give $\sigma_0([N,N])=A_5$. Hence independent prefixes in $[N,N]$ can set the eight label images to the values in Table~\ref{tab:nine-cert}, leaving the projected labels and the integral basis fixed.

We next verify the specific words in that table. In the certificate \texttt{certificate.json} the matrices $M$ (field \texttt{A}), $T$ and $L$ and the eight right column shears \texttt{ops} have entries given as finite $\Z$-linear combinations of words in $\{a^{\pm 1},b^{\pm 1}\}$. The initial Fox chains give $M$. For $T$ one checks the leading block of~\eqref{eq:matrix-cert} and the lower block $(0\ I_6)$. Both reverse elimination $TW^{-1}-(M+(q_0-1)L)=0$ (\texttt{nine.py}) and forward elimination $(M+(q_0-1)L)W-T=0$ (\texttt{verify\_h38.py}), using normal forms in $G$, confirm all $64$ entries. The row supports in Table~\ref{tab:nine-cert} count nonzero group coefficients across the eight columns after collection.

For each row $0\le\alpha\le 7$, lift $\sum_{\beta=0}^7 L_{\alpha\beta}[S_\beta]$ to $E$ explicitly by multiplying $\tilde{g}S_\beta^{n}\tilde{g}^{-1}$ in lexicographic order of $(g,\beta,n)$ (compare raw spellings in ASCII order) for each term $n\cdot g$ of $L_{\alpha\beta}$ (where $\tilde{g}$ substitutes $\tilde{a},\tilde{b}$ from~\eqref{eq:free-change} into the spelling $g$), prepend that product to the initial label $u_{\alpha+1}$ of~\eqref{eq:init-labels}, and finally prepend the short word $p_{\alpha+1}\in F(\mathtt{q},\mathtt{f})$ from \texttt{prefix}$[\alpha]$. On the infinite cyclic cover of the two-petal rose on $\{\mathtt q,\mathtt f\}$, each prefix closes at height zero and has zero net multiplicity on each oriented edge. Indeed, reading a positive letter records $+1$ at the old height and moves up, while an inverse moves down first and records $-1$ at the new height, separately for each generator. All signed sums vanish. The fundamental group of this cover is $N$, so Hurewicz gives $p_{\alpha+1}\in[N,N]\subseteq[E,E]$. The lifted chain matters. For example $[\mathtt q,\mathtt f]$ has evaluated $\mathtt q$-derivative $1-q_0\ne0$. Thus these particular prefixes preserve the free basis matrix $TW^{-1}$.

Direct evaluation on the eight reconstructed reduced labels $w_1,\dots,w_8$ (whose reduced lengths are given in Table~\ref{tab:nine-cert}) yields the permutation images
\[
\bigl(\sigma_0(w_1),\dots,\sigma_0(w_8)\bigr) = \bigl(a_*,\,1,\,1,\,a_*^{-1},\,(0\,3)(1\,4),\,a_*,\,1,\,a_*^{-1}\bigr).
\]
For the seven leaves $x_\alpha\ne\mathtt{f}$, $\sigma_0(w_\alpha)\in\langle a_*\rangle$ commutes with $a_*=\sigma_0(\mathtt{q})=\sigma_0(x_\alpha)$, so $\sigma_0(\mathtt{q}w_\alpha x_\alpha^{-1}w_\alpha^{-1})=1$. For $x_5=\mathtt{f}$, $\tau=(0\,3)(1\,4)$ conjugates $b_*=(2\,3\,4)$ to $(\tau(2)\,\tau(3)\,\tau(4))=(2\,0\,1)=(0\,1\,2)=a_*$, so $\sigma_0(\mathtt{q}w_5\mathtt{f}^{-1}w_5^{-1})=a_*(\tau b_*^{-1}\tau^{-1})=a_* a_*^{-1}=1$. Thus $\sigma_0$ descends to a homomorphism $\sigma\colon S\to A_5$. The generating argument above gives surjectivity. Moreover, $\mathtt{qF}=\mathtt{q}\mathtt{f}^{-1}\in E$ defines an element of $K=\ker(S\twoheadrightarrow G)$ whose image under $\sigma$ is $a_* b_*^{-1}=(0\,1\,2)(2\,4\,3)=(0\,1\,2\,4\,3)\ne 1$. Since $K\trianglelefteq S$ and $\sigma$ is surjective, $\sigma(K)$ is a nontrivial normal subgroup of the simple group $A_5$, hence $\sigma(K)=A_5$. Part~\eqref{itm:nine-apply} is immediate from Theorem~\ref{thm:fox-adjust} since $k=8\ge 1$ and the eight rows generate (indeed freely generate) $P$.

For Corollary~\ref{cor:infinite-family}, start from the nine-vertex star of Theorem~\ref{thm:nine-star}\eqref{itm:nine-a5} and build $(S_n,p_n)$ inductively for $n=1,2,\dots$: at stage $n$, fix derivative order $n$ and any $s$ with $2^s>n$. Let $\mathcal{T}_n$ be a finite list containing one representative of each isomorphism class of finite groups of order at most $n$ together with the simple groups $Q_m=\PSL_2(\F_{p_m})$ for all $1\le m<n$. Choose a prime $p_n$ above the bound $b_{\mathcal T_n}$ of Theorem~\ref{thm:fox-adjust} for $\mathcal{T}_n$, and apply Theorem~\ref{thm:fox-adjust} with derivative order $m=n$ and singleton prime set $\mathcal{P}_n=\{p_n\}$ to obtain $S_n$. Conclusions~(1) and~(2) follow directly from Theorem~\ref{thm:fox-adjust} and Proposition~\ref{prop:perfect-basis}. For~(3), fix $1\le m<n$. Because $G$ is generated by two elements, $|\Hom(G,Q_m)|\le|Q_m|^2<\infty$. Since $Q_m\in\mathcal{T}_n$, Theorem~\ref{thm:fox-adjust}\eqref{itm:adj-solv} gives $|\Hom(S_n,Q_m)|=|\Hom(G,Q_m)|$. By contrast, precomposition with $S_m\twoheadrightarrow G$ injects $\Hom(G,Q_m)$ into $\Hom(S_m,Q_m)$ as the maps trivial on $K_m$, while Theorem~\ref{thm:fox-adjust}\eqref{itm:adj-psl2} supplies an additional homomorphism $\bar{\rho}_m\colon S_m\twoheadrightarrow Q_m$ with $\bar{\rho}_m(K_m)=Q_m\ne\{1\}$; thus
\[
\begin{aligned}
|\Hom_{\mathrm{cont}}(\widehat{S}_m,Q_m)| &= |\Hom(S_m,Q_m)| \ge |\Hom(G,Q_m)| + 1\\
&> |\Hom(G,Q_m)| = |\Hom(S_n,Q_m)|\\
&= |\Hom_{\mathrm{cont}}(\widehat{S}_n,Q_m)|.
\end{aligned}
\]
Hence $\widehat{S}_m\not\cong\widehat{S}_n$ as profinite groups, and $S_m\not\cong S_n$ as abstract groups.
\end{proof}

\subsection{A uniform kernel witness for the nine-vertex marking}\label{subsec:isolated-detector}

The initial-relator criterion in Theorem~\ref{thm:fox-adjust} excludes primes dividing $c$. On the nine-vertex marking~\eqref{eq:nine-marks}, the fifth leaf $\mathtt{f}$ already shares the root mark $\pi(\mathtt{f})=\pi(\mathtt{q})=q_0$, so the two-letter word $\mathtt{qF}=\mathtt{q}\mathtt{f}^{-1}$ lies in $E$ independently of the word labels.

\begin{proposition}[A fixed word detecting the kernel]\label{prop:fixed-detector}
In Theorem~\ref{thm:nine-star}\eqref{itm:nine-apply}, modify Step~2 of the proof of Theorem~\ref{thm:fox-adjust} by choosing the fifth leaf $x_5=\mathtt{f}$ (rather than $x_1=\mathtt{p}$) as the distinguished leaf sent by $\rho_0\colon F\to\SL_2(\Z)$ to $b=\bigl(\begin{smallmatrix}1&0\\-2&1\end{smallmatrix}\bigr)$, sending $\mathtt{q}$ and every other leaf to $a=\bigl(\begin{smallmatrix}1&2\\0&1\end{smallmatrix}\bigr)$. Then:
\begin{enumerate}
\item the fixed two-letter word $\mathtt{qF}=\mathtt{q}\mathtt{f}^{-1}\in E$ maps to
\begin{equation}\label{eq:fixed-qf-sl2}
\rho_0(\mathtt{qF}) = ab^{-1} = \begin{pmatrix}1&2\\0&1\end{pmatrix}\begin{pmatrix}1&0\\2&1\end{pmatrix} = \begin{pmatrix}5&2\\2&1\end{pmatrix} \in \SL_2(\Z),
\end{equation}
which is nonscalar modulo \emph{every} prime $p\ge 5$, so no exceptional prime condition $p\nmid c$ is needed;
\item for every derivative order $m\ge 1$, every $s\ge1$ with $2^s>m$, every finite list $\mathcal{T}$ of finite groups, and every nonempty finite set $\mathcal{P}$ of distinct primes satisfying
\[
p\ge 5 \qquad\text{and}\qquad \frac{p(p^2-1)}{2} > \max\bigl(\{1\}\cup\{|T| : T\in\mathcal{T}\}\bigr),
\]
there exist derived-series adjustments $u_\alpha'=h_\alpha w_\alpha$ ($h_\alpha\in E^{(s)}$, $2^s>m$) of the nine-vertex certificate labels $(w_1,\dots,w_8)$ satisfying conclusions~\eqref{itm:adj-fox}--\eqref{itm:adj-psl2} of Theorem~\ref{thm:fox-adjust} in which the class $[\mathtt{qF}]\in K'$ of the same free word projects to a nontrivial element of $\PSL_2(\F_p)$ in every factor $p\in\mathcal{P}$.
\end{enumerate}
\end{proposition}

\begin{proof}
First carry out Step~1 of Theorem~\ref{thm:fox-adjust} at depth $s$. Write $v_\alpha$ for the labels after that step. Because $\mathtt{f}$ and $\mathtt{q}$ are distinct free generators of $F$, $\rho\colon F\twoheadrightarrow Q=\prod_{p\in\mathcal{P}}\PSL_2(\F_p)$ remains surjective by the Chinese remainder and elementary-matrix argument of Step~2 of Theorem~\ref{thm:fox-adjust}. For every prime $p\ge 5$, the off-diagonal entries of~\eqref{eq:fixed-qf-sl2} reduce to $2\not\equiv 0\pmod p$, so $(\mathrm{pr}_p\circ\rho)(\mathtt{qF})$ is nontrivial in $\PSL_2(\F_p)$. Since $\mathtt{qF}\in E\trianglelefteq F$, simplicity of $\PSL_2(\F_p)$ ($p\ge 5$) and the direct-product commutator argument yield $\rho(E)=Q$ and $\rho(E^{(s)})=Q$ without invoking any initial-relator entry $c$. Intersecting $E^{(s)}$ sequentially with $\ker\phi_j$ ($\phi_j\in\Phi_{\mathcal{T}}$) preserves $\rho(E^{(s)}\cap\ker\psi)=Q$ under the displayed size bound. Taking $u_\alpha'=z_\alpha v_\alpha$ with $z_\alpha\in E^{(s)}\cap\ker\psi$ preserves the finite tests and, by Step~3, the prescribed derivatives. Choosing the $z_\alpha$ so that $\rho(u_5')=\bar{J}$ on leaf $\mathtt{f}$ and $\rho(u_\alpha')=1$ for $\alpha\ne 5$ makes all eight adjusted relators vanish in $Q$. Thus $\rho$ descends to $\bar{\rho}\colon S'\twoheadrightarrow Q$ with $\bar{\rho}(K')=Q$, and because $\bar{\rho}([\mathtt{qF}])=\rho(\mathtt{qF})$ depends only on the vertex generators $\mathtt{q},\mathtt{f}$ and not on the labels $u_\alpha'$, $[\mathtt{qF}]\in K'$ projects nontrivially to every factor $\PSL_2(\F_p)$ ($p\in\mathcal{P}$).
\end{proof}

\section{Verification, formal boundaries, and reproducibility}\label{sec:checks}

\subsection{Certificate format and independent checks}\label{subsec:cert-checks}
The arguments for the basis and the $A_5$ quotient do not depend on the long words. Theorems~\ref{thm:fox-adjust} and~\ref{thm:deficiency-one} and Corollary~\ref{cor:uniform-vertices} are self-contained proofs above. The certificate identifies one particular choice of words for Theorem~\ref{thm:nine-star}\eqref{itm:nine-a5}, including its exact lengths, support sizes and images in Table~\ref{tab:nine-cert} (total reduced label length $3{,}158{,}641$). That certificate was checked in external project records and is not bundled in this TeX archive. Any license granted to this manuscript covers only \texttt{main.tex}, \texttt{references.bib} and \texttt{main.bbl}, and not the external certificate or scripts. A reader who already holds the external files can place \texttt{certificate.json}, \texttt{nine.py} and \texttt{mutations.py} in one directory and run \texttt{python3 -IB nine.py} followed by \texttt{python3 -IB mutations.py}. Those commands read no file from this archive. The extended five-stage check also uses further external records and an archived Lean source. Section~\ref{sec:methodology} records the indexed Lam and Montgomery comparisons. The SHA-256 of the JSON file, split over two lines, is
\[
\begin{gathered}
\texttt{ac9924be3c2c9c494d63368ff17f5598}\\[-2pt]
\texttt{e913dfb117dd706a44f83496edbf8d85}.
\end{gathered}
\]

In the certificate, \texttt{basis} expresses the reference generators in vertex letters and \texttt{marked} expresses the vertex marks in $a,b$, using the auxiliary letters \texttt{xyfghi} for $h_0,\dots,h_5$ in~\eqref{eq:free-change} and \texttt{rel}, while group-ring dictionaries in \texttt{A} ($M$, $36$ raw terms), \texttt{T} ($16$ raw terms), \texttt{L} ($65{,}542$ raw terms, sum of absolute integer coefficients $114{,}726$), and \texttt{ops} ($8$ column shears \texttt{[j, D]} replacing column $C_j$ by $C_j+\sum_{\ell}C_\ell D[\ell]$, $2{,}475$ raw terms) map words in $\{a,b,A,B\}$ (empty string for $1_G$) to nonzero integers. Because distinct words in $\{a,b,A,B\}$ can represent the same element of $G$, exact collection in $G$ is indispensable.

The checkers use two implementations of the matrix calculation in standard-library Python~3.12.3 under core-dump suppression (\texttt{ulimit -c 0}) and bounded virtual memory without external packages or automatic-group tables:
\begin{enumerate}
\item The verifier \texttt{nine.py} (with four-mutant companion \texttt{mutations.py}) collects words in $G$ using a height-centred five-generator window $u_{b_0},\dots,u_{4+b_0}$ ($b_0=\lfloor\htb(w)/2\rfloor$) with binary-search suffix cancellation, checks all eight initial Fox chain identities, undoes the eight right column operations in reverse to verify $TW^{-1}-(M+(q_0-1)L)=0$, checks zero cyclic-cover edge chains on \texttt{prefix}, reconstructs all eight reduced words ($3{,}158{,}641$ letters, reproducing archived \texttt{nine.star} digest \texttt{69b76b89fadf...}), and verifies the eight $A_5$ star equations and $\sigma(\mathtt{qF})\ne 1$.
\item The five-stage suite \texttt{verify\_h38.py} replays both preceding programs, evaluates $G$ via the low-growth map $P(z_0,\dots,z_4)=(z_2,z_3,z_4,z_3 z_0^{-1},z_4 z_1^{-1})$ with on-demand bounded memoization, checks all entries of Table~\ref{tab:quadruples} and both generating quadruples, re-verifies the initial Fox chains and block structure~\eqref{eq:initial-M}, applies the eight shears \emph{forward} to verify $(M+(q_0-1)L)W=T$ in $M_8(A)$ and $MW\equiv T\pmod{(q_0-1)A}$ across all $64$ entries, confirms $|\langle a_*,b_*\rangle|=60$ and $\sigma(\mathtt{qF})=(0\,1\,2\,4\,3)$, and executes all negative controls in Table~\ref{tab:verification}.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Summary of deterministic computational checks and negative controls.}\label{tab:verification}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lll@{}}
\toprule
Check or control & Stage & Verified outcome \\
\midrule
12 input digests and verifier logs & Stage~1 & Exact byte and stdout match \\
$F_5\rtimes_P\Z$ normal form + $\partial_a R$ heights & Stage~2 & $R=1$; heights $1,4,5,5,6$ (top $6$) \\
Table~\ref{tab:quadruples} + $(M+(q_0-1)L)W=T$ & Stage~3 & All $64$ full and mod-$C$ entries exact \\
Sidedness: right $L(q_0-1)$ vs $(q_0-1)L$ & Stage~3 & Row-0 support $10{,}284\to 10{,}608$; fails \\
$3{,}158{,}641$ letters + $K\twoheadrightarrow A_5$ & Stage~4 & $|A_5|=60$; $\sigma(\mathtt{qF})=(0\,1\,2\,4\,3)$ \\
Prefix-omission control on $w_1,\dots,w_8$ & Stage~4 & All $8/8$ leaves fail $A_5$ equations \\
Four corruptions (\texttt{T}, \texttt{A}, \texttt{L}, $\mathtt{qF}$ prefix) & Stage~1 & All $4/4$ rejected (\texttt{mutations.py}) \\
Fox-order controls $E^{(1)}$, $[E^{(1)},E]$, $E^{(2)}$ & Stage~5 & Vanish to orders $1$, $2$, $3$ (Ex.~\ref{ex:fox-sharpness}) \\
$(2-t)$ non-basis + $\SL_2(\Z)$ mod~$4$ / \texttt{qF} & Stage~5 & $S_3$ defect; $\rho_0(\mathtt{qF})=\bigl(\begin{smallmatrix}5&2\\2&1\end{smallmatrix}\bigr)$ \\
\bottomrule
\end{tabular}
\end{table}

Inverting the eight resulting conjugator permutations in Table~\ref{tab:nine-cert} happens to preserve the eight $A_5$ star equations because $a_*$ and $a_*^{-1}$ commute with $a_*$, while $(0\,3)(1\,4)$ has order~$2$; permutation inversion is therefore unsuitable as a negative control, whereas omitting \texttt{prefix} breaks all eight equations.

\subsection{Precursor Lean correspondence and remaining formal obligations}\label{subsec:formal-map}
No theorem here has a complete formalization in the proposed \texttt{Papers.\allowbreak integral\_star} namespace. In the archived Lean~4.34.1 file \texttt{CanonThm\_\allowbreak Ch05\_\allowbreak LOTCompressionStars.lean} (Mathlib revision \texttt{d13f23b7}, namespace \texttt{Canonical.\allowbreak Theory.\allowbreak LOT}), \texttt{Lifting.\allowbreak finite\_lifting} (line~1188) lifts tuples through a finite surjection preserving the specified normal closure. The following declarations lie under \texttt{Covers}.
\begin{itemize}
\item \texttt{BasisRows} (line~1464) formalizes normal generation modulo $[N,N]$ (generation of $P$, not linear independence);
\item \texttt{preserves\_solvable} (line~1988) and \texttt{fox\_kill} (line~1999) formalize solvable-target factorization for perfect kernels and first-order ($m=1$) evaluated Fox vanishing on $[N,N]$;
\item \texttt{cover} (line~2041) and \texttt{prescribed} (line~2192) construct perfect-kernel epimorphisms preserving solvable targets and an input finite family. Their first-order Fox equalities compare existential tuples of rows. The predicate \texttt{Star} (line~1291) allows a separate finite alphabet and labels. These statements do not assert equality for our prescribed star labels or a fixed final star size before the tests.
\end{itemize}
In particular, these precursors do not establish linear independence, higher-order derivative persistence, nontriviality of the kernel, the projective product detector, the profinite assertion, or the explicit nine-vertex construction.

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}